\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,tikz,microtype}
\usepackage[hidelinks]{hyperref}
\author{Obinna Okechukwu}
\hypersetup{pdftitle={Most convex bodies are not Turan domains},pdfauthor={Obinna Okechukwu},pdfsubject={Harmonic analysis and convex geometry},pdfkeywords={Turan domain, positive definite functions, polar body, convex body, Blaschke-Santalo inequality}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathcal T}\newcommand{\N}{\mathcal N}
\newcommand{\ind}{\mathbf1}\newcommand{\supp}{\operatorname{supp}}
\newcommand{\inter}{\operatorname{int}}\newcommand{\re}{\operatorname{Re}}

\DeclareMathOperator{\sinc}{sinc}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\definecolor{cold}{HTML}{125F76}
\definecolor{warm}{HTML}{A34520}
\title{Most convex bodies are not Tur\'an domains}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For an origin-symmetric convex body \(K\), let \(\mathcal T(2K)\) be the supremum of \(\int f\) over continuous positive definite functions supported in \(2K\) with \(f(0)=1\). The normalized autocorrelation of the indicator of \(K\) attains the value \(|K|\). We show that not every origin-symmetric convex body is a Tur\'an domain. This disproves the conjecture discussed by Kolountzakis and R\'ev\'esz and its equivalent formulation by Vaaler and Kelly. In every dimension at least two, strict inequality holds on a Hausdorff open dense set. We give an explicit strictly convex planar example. The construction uses interference between nearby boundary points to preserve Fourier positivity.

A polar-volume upper bound with a correction vanishing exactly on ellipsoids yields a lower bound for the Blaschke--Santal\'o deficit. Near the unit ball the relative excess is \(o(\|h_K-1\|_{C^2}^2)\), where \(h_K\) is the support function. Along deformations \(h_s=1+\sum_{i=1}^m s^ip_i\) with even polynomials \(p_i\) on the sphere, the excess is smaller than every power of \(|s|\). We also bound the distance of every real competitor attaining at least \(|K|\) from the normalized autocorrelation in terms of the volume product. Along the same deformations this distance vanishes to every order.
\end{abstract}


\section{The volume question}

Let \(K=-K\) be a convex body in \(\R^d\). Write \(|K|\) for its volume and set
\[
 \T(2K)=\sup\left\{\int_{\R^d} f(x)\,dx:
 \begin{array}{l} f\text{ continuous and positive definite},\\
 f(0)=1,\quad \supp f\subseteq 2K
 \end{array}\right\}.
\]
There is a reason to expect the answer to be exactly \(|K|\). If \(g\) is supported in \(K\), then \(g*\widetilde g\) is supported in \(K-K=2K\), and
\[
 \frac{\int g*\widetilde g}{(g*\widetilde g)(0)}
 =\frac{|\int_K g|^2}{\int_K|g|^2}\le |K|
 \qquad (0\ne g\in L^2(K)).
\]
Equality holds for the indicator of \(K\). In particular, if \(A_K=\ind_K*\ind_{-K}\), then
\begin{equation}\label{auto}
 A_K(0)=|K|,\qquad \int A_K=|K|^2,\qquad
 \widehat A_K=|\widehat{\ind_K}|^2 .
\end{equation}
Thus \(\T(2K)\ge |K|\), with equality if one restricts the problem to these autocorrelations or even to sums of them. Does the larger class of positive definite functions change the answer?

\begin{theorem}\label{generic}
For each \(d\ge2\), the set
\begin{equation}\label{defN}
 \N_d=\{K=-K\subset\R^d:\ K\text{ is a convex body and }\T(2K)>|K|\}
\end{equation}
is open and dense in the Hausdorff space of origin-symmetric convex bodies. Both polytopes and bodies with smooth boundary of positive curvature are dense in \(\N_d\).
\end{theorem}

\begin{theorem}\label{example}
The strictly convex planar body
\begin{equation}\label{star}
 K_\star=\{(x,y): |y|+x^2+|x|+(|x|-1/4)_+\le1\}
\end{equation}
has area \(29/24\) and satisfies
\begin{equation}\label{numerical}
 1+5\cdot10^{-45}<\T(2K_\star)/|K_\star|<1.02081 .
\end{equation}
The strict lower bound holds even for compact support in \(\inter(2K_\star)\).
\end{theorem}

Here \(t_+=\max(t,0)\). The small number in the lower bound measures how conservative one explicit choice of frequency is. The proof of strict inequality needs no numerical computation. In particular, the two bounds in \eqref{numerical} do not give the order of magnitude of the excess.

The certified margin also yields an explicit polygonal counterexample. Remark~\ref{polygon} encloses \(K_\star\) in a symmetric polygon whose added area is smaller than that margin.

The planar example alone gives counterexamples in all higher dimensions. By the product formula \cite[Corollary~2]{groups}, proved again in Proposition~\ref{products}, and equality for intervals,
\[
 \frac{\T(2(K_\star\times[-1,1]^{d-2}))}{|K_\star\times[-1,1]^{d-2}|}
 =\frac{\T(2K_\star)}{|K_\star|}>1 \qquad(d>2).
\]
Openness follows from continuity. Section~\ref{creases} proves density by constructing a counterexample near an arbitrary body.

\subsection{The conjecture and its variants}
For a symmetric open set \(U\), the traditional formula is \(\T(U)=2^{-d}|U|\). A set satisfying it is called a \emph{Tur\'an domain}. For \(U=\inter(2K)\) this is the equality above, since contraction makes the support conventions equivalent (Lemma~\ref{continuity}). We shall also call \(K\) a Tur\'an domain in this case, by dilation.

Siegel~\cite{siegel} studied the Euclidean extremal problem for ellipsoids in connection with lattice points. Tur\'an's question to Stechkin concerned an interval on the circle~\cite{stechkin,abhex,br}. The conjecture we address concerns all symmetric convex bodies in Euclidean space. Kolountzakis and R\'ev\'esz~\cite[\S0]{kr} considered it very likely that every such body is a Tur\'an domain. R\'ev\'esz~\cite{survey} states the conjecture explicitly. In 2025 Kolountzakis, Lev and Matolcsi~\cite[\S\S1, 6.6]{klm} asked whether even one bounded open symmetric convex set fails to be a Tur\'an domain. Theorem~\ref{generic} shows that the equality cases form a closed nowhere dense set.

There are two broad sources of equality. For balls one can average over rotations and use a radial decomposition into autocorrelations with half the support radius. See Gorbachev~\cite{gor}, Rudin~\cite{rud}, the proof in~\cite[Theorem~C and the argument following it]{kr}, and Gabardo's dual construction~\cite{gab}. Manov~\cite{manov} treats radial weights on the ball. For translational tiles the upper bound comes instead from periodization. Arestov and Berdysheva treated the hexagon and tiling polytopes~\cite{abhex,ab}. Kolountzakis and R\'ev\'esz~\cite[Theorem~1 and Corollary~1]{kr} proved equality for spectral convex domains and hence for tiles. The product identity~\cite[Corollary~2]{groups} combines these examples. Applied to \(K_\star\), it now shows that \(\T(2K)/|K|\) is unbounded as the dimension grows.

Theorem~\ref{example} also disproves the conjecture of Vaaler and Kelly recorded in Bianchi and Kelly's Fourier proof of the Blaschke--Santal\'o inequality~\cite[\S4, Conjecture]{bk}. Their variational quantity \(\eta(U)\) is \(1/\T(U)\), as we verify in Section~\ref{profiles}. The proposed identity \(\eta(U)=2^d/|U|\) therefore fails in the direction \(\eta(2K_\star)<1/|K_\star|\).

The distinction between support and sign is essential. In the Delsarte problem one permits \(f\le0\) outside \(2K\). Kolountzakis, Lev and Matolcsi~\cite[Theorem~6.4 and Corollaries~6.5--6.6]{klm} show that a nontile has strict Delsarte gain and propose seeking a nontile for which the two constants agree. A ball in dimension at least two illustrates the difficulty. Its Delsarte gain is strict while its Tur\'an gain is zero. Our construction works directly with compact support.

\subsection{Why a perturbation can succeed}
The normalization in \eqref{auto} suggests a precise task. Keep the integral of \(A_K\) at least \(|K|^2\) and lower its value at zero. In frequency space this means keeping the value at zero and decreasing the total mass of a nonnegative function. A positive bump, however small, cannot be subtracted at a zero of \(\widehat{\ind_K}\). At such a point the original square is already zero, so subtraction would make the new transform negative and destroy positive definiteness.

We instead look for a direction in which, at high frequency, several boundary points contribute on the same scale. Suppose the leading term of the transform, after rescaling, is
\[
 P(\xi)=\sum_j a_j\cos(p_j\cdot\xi+\vartheta_j),\qquad p_j\in\partial K.
\]
A term \(e^{-iv\cdot\xi}\) becomes a translation by \(v\) when we localize the perturbation. For a strictly convex body, the mixed terms of \(P^2\) give translations by \(\pm p_j\pm p_k\) strictly inside \(2K\). The diagonal terms give the desired constant coefficient but also translations by \(2p_j\) on the boundary. Discarding the diagonal loses the entire mean.

The way out is to keep a \emph{difference of phases}. A small multiple of the squared sine of that difference is bounded by two diagonal terms. It has positive mean, and its only other translations are \(\pm2(p_1-p_2)\). These fit when the two points are close. Section~\ref{critsec} turns this elementary inequality into a perturbation valid at every frequency. The perturbation has scale \(\Lambda^{-2\alpha}\) when the indicator transform has scale \(\Lambda^{-\alpha}\), because the quantity being perturbed is its square.

Section~\ref{plane} realizes this mechanism with four pairs of corners. Section~\ref{creases} creates three pairs near any body. Corners are useful for the construction. The passage to positive curvature uses openness and requires no corner in the final body.

\subsection{How close can the volume formula be?}
Write \(B\) for the unit ball, \(b=|B|\), \(h=h_K\) for the support function \(h_K(y)=\max_{x\in K}x\cdot y\), and \(K^\circ=\{y:h_K(y)\le1\}\). Set
\[
 G(K)=\frac{\T(2K)}{|K|}-1 .
\]
Theorem~\ref{generic} gives strict gain arbitrarily close to a ball in Hausdorff distance. How much of that gain can one see by differentiating the extremal value at the ball? Ellipsoids give a first test. Along a linear image of the ball the gain is identically zero, since the integral and the volume transform by the same determinant. The next result shows that even deformations which leave the family of ellipsoids can be indistinguishable from it to high order.

\begin{theorem}[Agreement near ellipsoids]\label{flat}
Fix \(d\ge2\). With \(\|\cdot\|_{C^2}\) the norm on \(C^2(S^{d-1})\), we have
\begin{equation}\label{near}
 G(K)=o\bigl(\|h_K-1\|_{C^2}^2\bigr)
 \qquad\text{as }h_K\longrightarrow1\text{ in }C^2 .
\end{equation}
If \(h_{K_s}=1+sg+o(s)\) in \(C^1\) for an even \(g\), then \(G(K_s)=o(s^2)\). If
\begin{equation}\label{polyshape}
 h_{K_s}=1+\sum_{i=1}^m s^i p_i
\end{equation}
with each \(p_i\) the restriction of an even polynomial, then \(G(K_s)=O_j(|s|^j)\) for every positive integer \(j\), with constants depending on the family. All statements apply at an ellipsoid after a fixed linear change of coordinates.
\end{theorem}

For instance, \(h_s(\theta)=1+s\cos(4\theta)\) defines a positively curved plane oval for \(|s|<1/15\). Its area and Theorem~\ref{flat} give
\[
 \T(2K_s)=\pi(1-15s^2/2)+O_j(|s|^j)\qquad(j=1,2,\ldots).
\]
No finite Taylor coefficient can detect a failure of equality on this path. This does not decide equality at any fixed nonzero parameter. Nor does Hausdorff density imply density in the \(C^2\) topology.

The extremal value alone does not tell us whether a competitor can look very different from the autocorrelation. To measure the difference put
\[
 C_K=A_K/|K|,\quad p(K)=|K||K^\circ|/b^2,\qquad
 d_K(f)=(2\pi)^{-d}\int_{\R^d}|\widehat f-\widehat C_K|.
\]
A \emph{competitive} function is a real admissible \(f\) with \(f(0)=1\) and \(I=\int f\ge |K|\).

\begin{theorem}[Stability of competitive functions]\label{shape}
Every competitive function satisfies
\[
 \|f-C_K\|_\infty\le d_K(f)\le 4\sqrt{1-p(K)}.
\]
Uniformly over these functions, \(d_{K_s}(f)=o(|s|)\) on the \(C^1\) paths of Theorem~\ref{flat}, and \(d_{K_s}(f)=O_j(|s|^j)\) for every \(j\) under \eqref{polyshape}.
\end{theorem}

The square root arises because the volume deficit controls a squared Hilbert space distance between square roots of Fourier transforms. Section~\ref{compatible} proves the global estimate and Section~\ref{paths} proves the two path estimates.

\subsection{What the lines have in common}
To bound \(\T\) from above, normalize \(\widehat f(0)=1\) and minimize the mass of \(\widehat f\). On each line, rescale by the support value \(h_K(\theta)\) to bring the projected support to \([-2,2]\). The ball inequality applied on these lines gives \(\T(2K)\le b^2/|K^\circ|\). This already yields a quadratic upper bound near a ball, since the first variations of the two volumes cancel. It leaves the little-oh assertion of Theorem~\ref{flat} unexplained.

The missing constraint is that all the line profiles come from a single function. Their second derivatives are determined by one Hessian. With \(\sigma\) spherical probability measure and \(d\omega_K=h^{-d}d\sigma\), define
\begin{align}
 \Phi_d(s)&=\min_{y\ge0}\{d(d+4)(s+y)^2/4+dy\},\label{phi}\\
 \Delta(K)&=\min_{A=A^\top}
 \frac{\int\Phi_d(\theta^\top A\theta/h(\theta)^2-1)\,d\omega_K}
      {\int d\omega_K} .\label{delta}
\end{align}
The two costs in \eqref{phi} arise from the even and odd parts of a one-dimensional factor. The former pays for changing a second moment, the latter for a first derivative whose square contributes to that same moment.

\begin{theorem}[Polar-volume bound]\label{polar}
For every origin-symmetric convex body,
\begin{equation}\label{upper}
 |K|\le\T(2K)\le\frac{b^2}{|K^\circ|(1+\Delta(K))}.
\end{equation}
The minimum in \eqref{delta} is attained. \(\Delta(K)\ge0\), with \(\Delta(K)=0\) exactly for ellipsoids. Ellipsoids attain both inequalities.
\end{theorem}
\begin{corollary}\label{stab}
The Blaschke--Santal\'o deficit satisfies
\[
 b^2-|K||K^\circ|\ge |K||K^\circ|\Delta(K).
\]
\end{corollary}
This follows by multiplying the inequalities in Theorem~\ref{polar}. The correction measures a weighted error in fitting \(h^2\) by a quadratic form. For stability in Banach--Mazur distance see B\"or\"oczky~\cite{bor}. Section~\ref{profiles} derives both branches of the cost and its invariance under linear changes of coordinates.

For Theorem~\ref{flat} we use compatibility through arbitrarily high finite order. Individual line factors need not fit together. A finite list of derivatives of the original transform does fit together, and we can realize that list by one function supported deep inside \(K\). Its integral is zero, so its pairing with the constant function on \(K\) vanishes. Sections~\ref{compatible}--\ref{paths} show why this cancellation leaves a squared approximation error. The same argument controls the shape of every competitor that does at least as well as the autocorrelation. Section~\ref{sampsec} returns to the interpretation of the extremal value in terms of sampling. The appendices give rational certificates for \eqref{numerical}.

\section{Support, normalization and lattice packings}\label{pre}
Our convention is
\[
 \widehat f(\xi)=\int_{\R^d}f(x)e^{-ix\cdot\xi}\,dx,\qquad
 \widetilde g(x)=\overline{g(-x)} .
\]
Positive definite means that \(\sum_{j,k}c_j\overline{c_k}f(x_j-x_k)\ge0\) for every finite test. The two-point test gives \(f(-x)=\overline{f(x)}\) and \(|f(x)|\le f(0)\). For continuous compactly supported \(f\), Bochner's theorem and uniqueness of the Fourier transform give equivalence with \(\widehat f\ge0\). Indeed in this case the representing finite positive measure has density \((2\pi)^{-d}\widehat f\). In the reverse direction Gaussian regularization at zero gives integrability of a nonnegative \(\widehat f\), and inversion gives the positive definite representation. Replacing \(f\) by its real part averages the transforms at \(\xi,-\xi\) and preserves \(f(0)\) and the integral. We may therefore use real even competitors. Integrating \(|f(x)|\le f(0)=1\) over the support gives the upper estimate in
\begin{equation}\label{simple}
 |K|\le\T(2K)\le |2K|.
\end{equation}

Even changing the set in place of \(K\) cannot improve the autocorrelation bound. If \(E\) has positive finite measure and \(E-E\subset 2K\),
then every compact \(C\subset E\) satisfies
\(2^d|C|\le |C-C|\le 2^d|K|\) by Brunn--Minkowski. Inner regularity gives
\(|E|\le |K|\).

\begin{lemma}\label{continuity}
The functional \(\T\) is monotone in the support set and satisfies \(\T(MU)=|\det M|\T(U)\) for every invertible linear map \(M\). The map \(K\mapsto\T(2K)/|K|\) is Hausdorff continuous. Requiring \(\supp f\) to be compactly contained in \(\inter(2K)\) does not change \(\T(2K)\).
\end{lemma}
\begin{proof}
Enlarging the support set retains every admissible test. The test
\(f\circ M^{-1}\) has the same value at zero as \(f\), and its integral is
multiplied by \(|\det M|\). Applying this also to \(M^{-1}\) gives equality.
For continuity choose \(\rho B\subset K\). If \(d_H(K,L)\le\delta_H<\rho\),
then \(|h_K-h_L|\le\delta_H\) on the sphere, so
\[
 (1-\delta_H/\rho)K\subset L\subset(1+\delta_H/\rho)K.
\]
Here we used \(h_K\ge\rho\) and the description of a convex body by its supporting half-spaces. Both volume and \(\T(2L)\) are squeezed between the corresponding multiples of their values at \(K\). Finally \(x\mapsto f(x/r)\), \(0<r<1\), has the same value at zero and integral \(r^d\int f\). Its support is contained in \(2rK\Subset\inter(2K)\). Let \(r\uparrow1\).
\end{proof}

\subsection*{Lattice packings}
Let \(\Gamma\) be a full-rank lattice of covolume \(c\) with \(\Gamma\cap\inter(2K)=\{0\}\), and suppose first that \(\supp f\Subset\inter(2K)\). The periodization \(\mathrm{Per}_\Gamma(x)=\sum_{\gamma\in\Gamma}f(x+\gamma)\) is continuous on the torus and \(\mathrm{Per}_\Gamma(0)=f(0)=1\). On its dual lattice (in angular frequency), its Fourier coefficients are \(c^{-1}\widehat f(\lambda)\ge0\). In particular its constant term cannot exceed its value at zero. To see this without assuming convergence of the Fourier series, pull back to a unit coordinate torus by a linear basis map, and convolve with a product of Fej\'er kernels. Each finite Fej\'er sum evaluated at zero is at least its nonnegative constant term. Its value converges to \(\mathrm{Per}_\Gamma(0)\) by continuity. Hence
\[
 c^{-1}\int_{\R^d} f\le1,\qquad \T(2K)\le c .
\]
Lemma~\ref{continuity} removes the compact-interior restriction. Thus
\(K\in\N_d\) gives a lower bound for the lattice covolume strictly larger
than \(|K|\). The converse comparison is inconclusive. An upper bound for
\(\T(2K)\) below a packing determinant does not compare \(\T(2K)\)
with \(|K|\).

For \(K=[-a,a]\), take \(\Gamma=2a\mathbb Z\). Its covolume is \(|K|\),
so the upper and lower bounds coincide. More generally, if \(K\) tiles by
a lattice, the covolume is \(|K|\) and no nonzero lattice point lies in
\(\inter(K-K)\). By the Venkov--McMullen theorem every convex translational tile admits a lattice tiling \cite{venkov,mcm}.
Section~\ref{sampsec} also gives equality for these bodies by sampling.
Thus neither changing the indicator in an autocorrelation nor packing by a lattice
supplies the strict lower bound. We next construct the perturbation that does.

\section{Lowering the value at the origin}\label{critsec}
We separate the argument into a finite trigonometric inequality and a localization step. In the first step a frequency of a trigonometric polynomial in \(\xi\) is a point of physical space. We shall call it a shift to distinguish it from the large Fourier frequency \(\Lambda e\) used in the second step.

\subsection{Keeping the constant term}
Fix distinct points \(p_1,\ldots,p_N\in\partial K\), \(N\ge2\), no two equal up to sign. Our spatial hypotheses are
\begin{equation}\label{points}
 p_j\pm p_k\in\inter(2K)\quad(j\ne k),\qquad p_1-p_2\in\inter K.
\end{equation}
The first condition keeps the mixed shifts off the boundary. For a strictly convex \(K\) it follows by taking midpoints, including midpoints with the reflected point. The second will keep a \emph{doubled} difference shift inside \(2K\). Let \(a_j\ne0,\vartheta_j\in\R\), let \(\alpha_j=p_j\cdot\xi+\vartheta_j\), and set \(P=\sum_j a_j\cos\alpha_j\).

The mixed terms have zero mean. To recover a positive mean we need an expression dominated by the sum of the diagonal squares and vanishing whenever both cosines vanish. The determinant of the two unit vectors \((\cos\alpha_j,\sin\alpha_j)\), \(j=1,2\), has just this vanishing property. Squaring it removes the sign and, crucially, retains only the phase difference.

\begin{lemma}[Determinant minorant]\label{det}
Set \(\gamma=\tfrac12\min(a_1^2,a_2^2)\) and
\begin{equation}\label{minorant}
 Q=2\sum_{j<k}a_ja_k\cos\alpha_j\cos\alpha_k+\gamma\sin^2(\alpha_1-\alpha_2).
\end{equation}
Then \(Q\le P^2\). In the expansion \(Q(\xi)=\sum_{v\in S}q_v e^{-iv\cdot\xi}\) one has \(S\subset\inter(2K)\) and \(q_0=\gamma/2>0\).
\end{lemma}
\begin{proof}
Write \(\sin(\alpha_1-\alpha_2)=u-v\), with \(u=\sin\alpha_1\cos\alpha_2\) and \(v=\cos\alpha_1\sin\alpha_2\). The inequality \((u-v)^2\le2u^2+2v^2\) gives
\[
 \sin^2(\alpha_1-\alpha_2)
 \le 2(\cos^2\alpha_1+\cos^2\alpha_2).
\]
Since \(2\gamma\le\min(a_1^2,a_2^2)\), after cancellation of the mixed terms, \(\gamma\) times this upper bound
is at most the first two diagonal terms of \(P^2\).
The products in \eqref{minorant} give the nonzero shifts
\(\pm p_j\pm p_k\). The squared sine gives \(0,\pm2(p_1-p_2)\), with
constant coefficient \(\gamma/2\). All nonzero shifts are interior
by \eqref{points}, whether or not some coincide.
\end{proof}

\subsection{From a local expansion to a global inequality}
The inequality \(Q\le P^2\) need not have a positive margin. We buy a margin by subtracting \(\delta(1+|u|^2)\) from \(Q\) in coordinates \(u\) centred at the high frequency. The constant covers the approximation error on bounded sets. The quadratic term ensures that the correction has the safe sign everywhere else. Multiplication by \(|u|^2\) costs only two derivatives of a compactly supported window, so this safeguard does not enlarge the support.

\begin{proposition}[Local asymptotic criterion]\label{criterion}
Suppose \eqref{points} holds. If for a unit vector \(e\) and \(\alpha>0\)
\begin{equation}\label{asympt}
 \Lambda^\alpha\widehat{\ind_K}(\Lambda e+u)
 =P(\Lambda e+u)+o(1)
\end{equation}
uniformly on every fixed bounded set of \(u\), then \(\T(2K)>|K|\).
\end{proposition}
\begin{proof}
We first thicken each shift of \(Q\) by the same small cube. Put
\(\chi_\ell=\ind_{[-\ell,\ell]}/(2\ell)\) and
\(\kappa_0(x)=\prod_{j=1}^d\chi_\ell^{*4}(x_j)\), supported on
\(C_\ell=[-4\ell,4\ell]^d\). Take \(\ell>0\) so small that
\(S+C_\ell\subset\inter(2K)\) and \(0\notin v+C_\ell\) for nonzero \(v\in S\).
We use four convolutions to obtain both a nonnegative transform and two continuous derivatives. The window \(\kappa_0\) is \(C^2\) and has support \(C_\ell\). Indeed the triangle
\(\chi_\ell^{*2}(s)=(2\ell-|s|)_+/(4\ell^2)\) has squared norm \(1/(3\ell)\).
Its weak derivative has squared norm \(1/(4\ell^3)\). Its autocorrelation is
\(C^2\), with second derivative the negative autocorrelation of that
\(L^2\) derivative. Thus
\begin{gather}
 W(u)=\widehat\kappa_0(u)=\prod_{j=1}^d\sinc(\ell u_j)^4\in[0,1],\label{window}\\
 \kappa_0(0)=(3\ell)^{-d},\qquad
 \frac{-\Delta\kappa_0(0)}{\kappa_0(0)}=\frac{3d}{4\ell^2}.
\end{gather}
Here \(\sinc t=\sin(t)/t\), extended at zero. Choose \(\delta>0\) such that \(\delta(1+3d/(4\ell^2))<q_0\). Put \(u=\xi-\Lambda e\). The real function
\[
 \mathfrak b_\Lambda(\xi)=W(u)\{\delta(1+|u|^2)-Q(\xi)\}
\]
is the Fourier transform of
\[
 g_\Lambda(x)=\delta e^{i\Lambda e\cdot x}(\kappa_0-\Delta\kappa_0)(x)
 -\sum_{v\in S}q_v e^{i\Lambda e\cdot(x-v)}\kappa_0(x-v).
\]
The translates with \(v\ne0\) vanish at the origin. Thus
\(g_\Lambda\) is continuous, is supported in \(\inter(2K)\), and has
\(g_\Lambda(0)=-D\), where
\begin{equation}\label{loss}
 D=\kappa_0(0)\{q_0-\delta(1+3d/(4\ell^2))\}>0 .
\end{equation}

The sign of the correction at zero in physical space has now been fixed independently of \(\Lambda\). It remains to check the sign of the perturbed transform. Only one ball of fixed radius requires an asymptotic estimate. Choose \(R\) so that
\(\delta R^2>\|Q\|_\infty\). Then \(\mathfrak b_\Lambda\ge0\) for \(|u|>R\).
On \(|u|\le R\), set \(F=\Lambda^\alpha\widehat{\ind_K}\).
By \eqref{asympt} and boundedness of \(P\), for sufficiently large
\(\Lambda\) we have \(|F|^2\ge P^2-\delta(1+|u|^2)\). Since \(Q\le P^2\)
and \(0\le W\le1\),
\begin{equation}\label{sign}
 |F|^2+\mathfrak b_\Lambda=(1-W)|F|^2+
 W\{|F|^2+\delta(1+|u|^2)-Q\}\ge0 .
\end{equation}
Symmetry of \(K\) makes \(\widehat{\ind_K}\) real and even. Since \(|F|^2\) is even, this remains true after averaging the left side at opposite frequencies. The resulting physical-space candidate is
\[
 f_\Lambda=A_K+\Lambda^{-2\alpha}\re g_\Lambda .
\]
Its transform is nonnegative and its support lies in \(2K\). For
\(\Lambda>R\), the frequency \(\xi=0\) lies outside the chosen ball, so
\(\mathfrak b_\Lambda(0)\ge0\) and \(\int f_\Lambda\ge |K|^2\).
But \(f_\Lambda(0)=|K|-D\Lambda^{-2\alpha}\) is strictly smaller than
\(|K|\) and still positive for large \(\Lambda\). Dividing by this value
gives an integral strictly greater than \(|K|\).
\end{proof}

\begin{remark}
The argument guarantees a relative gain of at least
\(D/(|K|\Lambda^{2\alpha}-D)\). It does not estimate the optimum from
above. A function giving any strict gain cannot be a sum of
autocorrelations of factors supported on translates of \(K\). Indeed, for
one such \(g\in L^2\), Cauchy--Schwarz gives
\[
 \int g*\widetilde g=\left|\int g\right|^2\le |K|\int |g|^2
 =|K|(g*\widetilde g)(0).
\]
The inequality persists for finite sums and for uniform limits of such sums on \(2K\). Taking the square root of a nonnegative transform alone gives no support control on the factor. Compare the one-dimensional theorem~\cite{boas,egr} and Rudin's radial decomposition~\cite{rud,kr}.
\end{remark}

\section{A counterexample bounded by parabolic arcs}\label{plane}
There are two competing design requirements. A corner gives a boundary contribution to the Fourier integral, while curvature between corners puts the mixed shifts strictly inside the support. We choose a piecewise quadratic graph with no horizontal tangent on any open arc. Two integrations by parts will then recover the corner contributions and bound the entire remainder.
Let \(K_\star\) be as in \eqref{star}. It is the region between the graphs \(y=\pm H(x)\), where
\[
 H(x)=1-x^2-|x|-(|x|-1/4)_+,\qquad -1/2\le x\le1/2 .
\]
The term \(-x^2\) makes the upper graph strictly concave. The lower graph is strictly convex, and they meet only at the two endpoints. Thus open chords between points with different first coordinates lie strictly between the two graphs. The same holds for the open vertical chord through two distinct boundary points. This proves strict convexity. By symmetry its area is
\[
 4\left(\int_0^{1/4}(1-x^2-x)\,dx+
 \int_{1/4}^{1/2}(5/4-x^2-2x)\,dx\right)=29/24.
\]
Take the four boundary points
\[
 p_1=(0,1),\quad p_2=(1/4,11/16),\quad
 p_3=(-1/4,11/16),\quad p_4=(1/2,0).
\]
Figure~\ref{fig:minorant-frequencies} locates these points and the shifts in the minorant. Figure~\ref{fig:chord} magnifies the clearance at a mixed shift. At \(p_1-p_2=(-1/4,5/16)\) the defining expression in \eqref{star} is \(5/8\). Hence \eqref{points} holds.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.88]
\newcommand{\outline}{\draw[thick,cold,samples=81,domain=-.5:.5] plot(\x,{1-\x*\x-abs(\x)-max(abs(\x)-.25,0)});
\draw[thick,cold,samples=81,domain=-.5:.5] plot(\x,{-1+\x*\x+abs(\x)+max(abs(\x)-.25,0)});}
\begin{scope}\outline
\foreach \x/\y in {0/1,.25/.6875,-.25/.6875,.5/0,0/-1,.25/-.6875,-.25/-.6875,-.5/0} \fill (\x,\y) circle(1.4pt);
\node[above] at(0,1){\scriptsize \(p_1\)};
\node[right] at(.25,.6875){\scriptsize \(p_2\)};
\node[left] at(-.25,.6875){\scriptsize \(p_3\)};
\node[right] at(.5,0){\scriptsize \(p_4\)};
\end{scope}
\begin{scope}[xshift=3.15cm]\outline
\foreach \x/\y in {0/1,.25/.6875,-.25/.6875,.5/0,0/-1,.25/-.6875,-.25/-.6875,-.5/0}
 \draw[cold,fill=white] (\x,\y) circle(1.85pt);
\foreach \i/\x/\y in {1/0/1,2/.25/.6875,3/-.25/.6875,4/.5/0}{
\foreach \j/\X/\Y in {1/0/1,2/.25/.6875,3/-.25/.6875,4/.5/0}{
\ifnum\i<\j\relax
\foreach \s in {-1,1}\foreach \t in {-1,1}{
\fill[black] ({(\s*\x+\t*\X)/2},{(\s*\y+\t*\Y)/2}) circle(1.15pt);}
\fi}}
\fill (0,0) circle(1.15pt);
\foreach \s in {-1,1}\fill[warm] ({\s*.25},{-\s*.3125}) circle(2.2pt);
\end{scope}
\end{tikzpicture}
\caption{The eight corners of \(K_\star\) (left) determine the shifts (right), drawn at half scale. The hollow boundary points would come from the diagonal squares. The determinant replaces them by the two larger interior dots and the origin.}\label{fig:minorant-frequencies}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=17cm,y=45cm,font=\small]
\draw[cold,thick,domain=0:.5,samples=40] plot (\x,{.25*\x-.5*\x*\x});
\draw[dashed] (0,0)--(.5,0);
\foreach \x/\labelname in {0/{2p_1},.5/{2p_2}}{
 \draw[cold,fill=white] (\x,0) circle(2pt);
 \node[below] at (\x,0) {\(\labelname\)};}
\fill[warm] (.25,0) circle(2pt) node[below=3pt]{\(p_1+p_2\)};
\draw[warm,<->] (.25,.001)--(.25,.03025) node[midway,right]{\(1/32\)};
\end{tikzpicture}
\caption{Clearance in \(2K_\star\). Subtracting the chord height \(2-5x/4\) from the boundary height gives \(x/4-x^2/2\), plotted with the vertical scale enlarged. At the midpoint the gap is \(1/32\), enough to thicken the shift.}
\label{fig:chord}\end{figure}

\subsection{The four leading phases}
Along a smooth arc the vertical phase is monotone. Its contribution at an endpoint is proportional to the reciprocal slope. The jump of this reciprocal across a corner is therefore the quantity that survives when the arcs are added.
\begin{lemma}\label{planarexp}
For \(t>0\),
\begin{equation}\label{planarmodel}
 t^2\widehat{\ind_{K_\star}}(s,t)=\sum_{j=1}^4a_j\cos(p_j\cdot(s,t))+E(s,t),
\end{equation}
where \((a_1,a_2,a_3,a_4)=(-4,8/15,8/15,4/3)\) and \(|E(s,t)|\le 2(s^2+14|s|+28)/t\).
\end{lemma}
\begin{proof}
Integrating in \(y\) gives \(2t^{-1}\int_{-1/2}^{1/2}e^{-isx}\sin(tH(x))\,dx\). Split at \(-1/4,0,1/4\). On each resulting interval let \(p=H'\), \(b_0=e^{-isx}/p\). Everywhere inside it \(|p|\ge1\), \(p'=-2\). The contribution to \(t^2\widehat{\ind_{K_\star}}\) is \(-2[b_0\cos(tH)]_l^r+2\int_l^r b_0'\cos(tH)\). The boundary terms at the breakpoints use the following slopes:
\begin{center}
\begin{tabular}{lrrr}\toprule
\(x\)&\(-1/4\)&\(0\)&\(1/4\)\\\midrule
\(H'(x-)\)&\(5/2\)&\(1\)&\(-3/2\)\\
\(H'(x+)\)&\(3/2\)&\(-1\)&\(-5/2\)\\
\(2(1/H'(x+)-1/H'(x-))\)&\(8/15\)&\(-4\)&\(8/15\)\\\bottomrule
\end{tabular}
\end{center}
At the outer endpoints the slopes are \(3,-3\). Each endpoint contributes
\(2/3\). Reflection combines the endpoint terms into the four cosines of
\eqref{planarmodel}. For the error integrate once more using
\((\sin(tH))'=tp\cos(tH)\). On each interval
\(|b_0'/p|\le |s|+2\) and \(|(b_0'/p)'|\le s^2+6|s|+12\).
Counting the two one-sided endpoints of each of the four intervals gives
eight endpoint terms. The integral terms have total length one.
In particular the total remainder is bounded by
\[
 \frac2t\{8(|s|+2)+(s^2+6|s|+12)\}
 =\frac2t(s^2+14|s|+28).
\]
\end{proof}
Take \(e=(0,1)\) and write \((s,t)=(u_1,\Lambda+u_2)\).
On a bounded set of \(u\), \(\Lambda^2/t^2\to1\) uniformly and the error
in \eqref{planarmodel} tends uniformly to zero. This is \eqref{asympt}
with \(\alpha=2\), so Proposition~\ref{criterion} gives strict gain.
Appendix~\ref{lowercert} makes one choice of \(\Lambda\) explicit.
The upper bound in \eqref{numerical} uses the support function of the same
body, computed on five intervals in Appendix~\ref{uppercert}.

\begin{remark}[From curved arcs to a polygon]\label{polygon}
Suppose a leading expansion uses all the vertices of a polygon. Two adjacent vertices lie on a common supporting line, so their sum is on the boundary of \(2K\). Choosing antipodal representatives merely changes a sum to a difference in \eqref{points}. The same obstruction occurs along an edge of a polytope in higher dimensions. This explains why the full vertex expansion cannot settle the regular octagon by Proposition~\ref{criterion}.

One can nevertheless specify a polygon in \(\N_2\). The key is to enlarge \(K_\star\) by less area than the certified gain. Let \(N=10^{23}\) and interpolate \(H\) linearly at the mesh points \(j/N\) in \([-1/2,1/2]\), obtaining \(H_N\). Since \(4\mid N\), the mesh includes every breakpoint. On each mesh interval \([a,b]\),
\[
 0\le H(x)-H_N(x)=(x-a)(b-x)\le1/(4N^2).
\]
The concavity and evenness of \(H_N\) make the region \(P_N\) given by
\(|x|\le1/2\), \(|y|\le H_N(x)+1/(4N^2)\) a symmetric convex polygon. It contains \(K_\star\), and Appendix~\ref{lowercert} gives
\[
 |P_N|\le |K_\star|+1/(2N^2)<\T(2K_\star)\le\T(2P_N).
\]
The slopes of consecutive chords strictly decrease, so the two graphs and the two vertical ends give \(2N+2\) sides. This large number reflects the precision of the enclosure. It gives no lower bound on the number of sides needed for strict gain.
\end{remark}

\section{Creasing an arbitrary body}\label{creases}
To apply Proposition~\ref{criterion} near an arbitrary body, we need
several boundary points to contribute in the \emph{same} Fourier direction.
Write \(w=(x,z)\in\R^m\times\R\), \(m=d-1\), and choose the vertical
direction. We first approximate the body by a smooth strictly convex
level set. Three nearby vertical lines will meet the creases of a small
perturbation. The six endpoints of these sections will account for the
whole leading term. The order of choices matters. We fix the strength of the creases before choosing their spacing, so that their slopes dominate the horizontal derivatives of the original surface. Figure~\ref{fig:crease} shows the distinction between a maximum and an off-axis corner.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.4cm,y=2.9cm,font=\small]
\draw[gray,dashed,domain=-1.55:1.55,samples=41] plot(\x,{1-.16*\x*\x});
\draw[thick,cold,domain=-1.55:1.55,samples=125] plot(\x,{1-.16*\x*\x-.28*abs(\x)-.28*max(0,abs(\x)-.65)});
\foreach \x/\lab in {-.65/{-\lambda},0/{0},.65/{\lambda}}{
 \draw[gray,dotted] (\x,-.12)--(\x,1);
 \node[below] at (\x,-.12) {\(\lab\)};
 \fill[warm] (\x,{1-.16*\x*\x-.28*abs(\x)}) circle(2pt);}
\node[right] at (1.15,.88) {original};
\node[left,cold] at (-1.19,.48) {creased};
\end{tikzpicture}
\caption{A schematic vertical section. Only the middle point maximizes height. At each of the other two points the two slopes have the same sign but different reciprocals, so their endpoint terms do not cancel.}\label{fig:crease}
\end{figure}

\begin{lemma}\label{smooth}
For any symmetric body \(L\) and \(0<\delta_0<1\) there are linear forms \(L_j\), an integer \(k\), and \(\beta_0>0\) such that
\[
 \begin{gathered}\Psi(w)=\sum_{j=1}^M L_j(w)^{2k}+\beta_0|w|^2,\\
 (1-\delta_0)L\subset\{\Psi<1\}\subset\{\Psi\le1\}\subset(1+\delta_0)L .\end{gathered}
\]
In particular \(\nabla^2\Psi\ge2\beta_0 I\) and its unit level is smooth with positive curvature.
\end{lemma}
\begin{proof}
For each point of \((1+\delta_0)\partial L\), separation from \(L\) supplies a linear functional whose maximum on \(L\) is one and whose value at that point is greater than one. Compactness gives finitely many such functionals. Include the reflected half-spaces. Their intersection \(\Pi_0=\bigcap\{|L_j|\le1\}\) contains \(L\), avoids \((1+\delta_0)\partial L\), and by convexity lies in \((1+\delta_0)L\). On \((1-\delta_0)L\) the sum of powers is at most \(M(1-\delta_0)^{2k}\). Make the quadratic summand uniformly less than \(1/2\) there, then choose \(k\) to make the sum less than \(1/2\). The outer containment follows term by term. The Hessian assertion is immediate. The origin is the unique critical point, and on a regular level the second fundamental form with the outward normal is the restriction of the Hessian divided by \(|\nabla\Psi|\).
\end{proof}

\begin{lemma}\label{tips}
After an orthogonal coordinate change one can fix \(\zeta>0\), then \(\lambda>0\) sufficiently small, so that
\begin{equation}\label{J}
 J(x,z)=\Psi(x,z)+\zeta\left(\sum_{j=1}^m |x_j|+(|x_1|-\lambda)_+\right),
 \qquad K=\{J\le1\},
\end{equation}
still satisfies \((1-\delta_0)L\subset K\subset(1+\delta_0)L\) in these coordinates. The three upper boundary points with \(x=0,\lambda e_1,-\lambda e_1\) satisfy \eqref{points}. At all six upper and lower points, \(\Psi_z\ne0\) and \(|\Psi_{x_j}|<\zeta/2\) for each \(j\).
\end{lemma}
\begin{proof}
Rotate a point of largest Euclidean norm in \(\{\Psi\le1\}\) to \((0,b_0)\), \(b_0>0\). The tangent plane there is horizontal because the enclosing ball of radius \(b_0\) touches there, and the level is regular. Thus \(\Psi_x=0,\Psi_z>0\) at the upper tip. At the antipode the derivatives have the opposite signs. The strict margin on the compact inner body lets us choose \(\zeta>0\) independent of \(\lambda\), since the added expression is bounded on that body uniformly in \(\lambda\). Strong convexity of \(J\) makes \(K\) strictly convex. On a vertical line with \(x=\pm \lambda e_1\), the added term is \(\zeta \lambda\). The two roots of \(J=1\) converge to \(z=\pm b_0\), by the implicit function theorem on each of these two curves. There cannot be other roots by strict convexity. The asserted derivative inequalities now follow by continuity, for fixed \(\zeta\). The upper points over \(0,\lambda e_1\) are arbitrarily close, so their difference belongs to \(\inter K\) by the fixed inner containment. All other required midpoints are interior by strict convexity.
\end{proof}

\subsection{Excluding other contributions}
In higher dimensions a crease contains a continuum of boundary points. To obtain a finite sum of phases we must exclude every other stationary contribution, including ones confined to a crease. The relevant test is stationarity of height \emph{on the slice obtained by fixing the active creases}.

\begin{lemma}[Rapid decay off the tips]\label{off}
Let \(\chi\) be a smooth compactly supported cutoff vanishing on neighborhoods of the six tips. Uniformly for \(u\) in a fixed bounded set and for every \(n\),
\[
 \int_K\chi(w)e^{-iu\cdot w}e^{-i\Lambda z}\,dw=O_{\chi,u\text{ bounded},n}(\Lambda^{-n}).
\]
\end{lemma}
\begin{proof}
\emph{1. Vertical extrema in a crease slice.}
Stratify the horizontal variables by their crease positions: \(x_j=0\) for \(j>1\), and \(x_1\in\{-\lambda,0,\lambda\}\) for the first variable. At a given boundary point pin exactly the coordinates on creases, and call the remaining ones free. If there are no free coordinates then the point is a tip. In the affine slice determined by the pinned values, put every free coordinate equal to zero. The upper and lower roots there, denoted by \(w_\pm=(x^*,z_\pm)\), belong to the six tips. For all other points of this slice, the convex tangent inequality and the free absolute-value terms give, at either root,
\begin{equation}\label{slicesupport}
 J(x,z)-1\ge\Psi_z(w_\pm)(z-z_\pm)+
 \tfrac{\zeta}{2}\sum_{j\text{ free}}|x_j|.
\end{equation}
Pinned crease terms cancel, and a free first coordinate contributes the additional nonnegative quantity \(\zeta(|x_1|-\lambda)_+\). This proves that the roots are the unique vertical extrema of the slice of \(K\).

\par\smallskip\noindent\emph{2. A free graph coordinate away from the tips.}
The preceding extrema are relative to the pinned slice: an off-axis tip
need not have a vertical normal to the whole body.
At the given point \(J\) restricted to the slice is differentiable. If all free horizontal derivatives vanished, its tangent inequality would show that the point is a vertical extremum, provided \(J_z\ne0\). Equation~\eqref{slicesupport} would then identify it as a tip. If also \(J_z=0\), it would be a global minimum on the slice, contrary to strict inequality \(J<1\) on the segment between its two roots. Thus some free coordinate, say \(x_j\), has nonzero derivative. Choose a small rectangular neighborhood avoiding its own creases. On every sign choice for the other coordinates the restricted formula for \(J\) extends smoothly across the faces. The \(x_j\)-derivative has the same nonzero value at the common point. The implicit function theorem on each such extension gives \(x_j=\beta(x_{\widehat j},z)\), with smooth and uniformly bounded \(z\)-derivatives after shrinking the patch. The allowed side of the graph is fixed by the sign of the derivative. \par\smallskip\noindent
\emph{3. Uniform decay on each graph patch.}
Integrate a smooth cutoff times \(e^{-iu\cdot w}\) first up to this endpoint (or from it). Within each sign sector the resulting amplitude is compactly supported in \(z\) with bounded derivatives of every fixed order. The sectors are cut out by conditions on \(x_{\widehat j}\) alone. Differentiating in \(z\) introduces no moving sector boundaries. Absolute bounds follow also after integrating the remaining bounded horizontal variables. Arbitrary integrations by parts in \(z\) prove the assertion on the patch. Interior patches are even simpler. A finite partition of unity gives the stated estimate.
\end{proof}

\subsection{Adding the incident sectors}
At a tip each horizontal variable has two one-sided slopes. Integrating on a single sector gives a product of reciprocal slopes. Adding sectors replaces each reciprocal by a difference of reciprocals, precisely the jump computed in the plane.

\begin{lemma}[Orthant vertex]\label{orthant}
Let \(\varpi,a_0\) be smooth up to the faces of the positive orthant near its vertex, with \(a_0\) compactly supported sufficiently near zero and real \(\varpi\) satisfying \(\partial_j\varpi(0)\ne0\) for every \(j\). Then
\[
 \int_{\R_+^m}e^{-i\Lambda \varpi(v)}a_0(v)\,dv
 =\frac{e^{-i\Lambda \varpi(0)}a_0(0)}
 {(i\Lambda)^m\prod_j\partial_j\varpi(0)}+O(\Lambda^{-m-1}).
\]
The error is uniform for amplitudes with a common sufficiently small support and bounded amplitude derivatives through order \(m+1\) (and fixed phase derivatives through order \(m+2\)).
\end{lemma}
\begin{proof}
Shrink the neighborhood to bound every \(|\partial_j\varpi|\) below on every incident face. Integrate once in each successive coordinate using \(e^{-i\Lambda \varpi}=(-i\Lambda\partial_j\varpi)^{-1}\partial_j(e^{-i\Lambda \varpi})\). In coordinate \(j\) take either the lower endpoint, with multiplier \(1/(i\Lambda\partial_j \varpi)\), or the term with the differentiated amplitude. After all \(m\) steps every term contains \(\Lambda^{-m}\). Only the choice of lower endpoint at every step leaves no variable of integration. In each other term choose a remaining variable and integrate once more. The resulting endpoint and bulk terms are bounded absolutely by the smoothness, support and derivative bounds, giving the extra inverse power. The argument only differentiates the restriction of the phase to a face in tangential coordinates.
\end{proof}

\begin{proposition}\label{tipsexp}
The creased body \eqref{J} satisfies \eqref{asympt} for \(\alpha=d\), with one nonzero cosine for each upper tip.
\end{proposition}
\begin{proof}
Take disjoint smooth tip cutoffs, equal to one near each tip, with antipodal cutoffs chosen by reflection. Complete them to a partition on \(K\). Lemma~\ref{off} applies to the remainder. At an upper tip \(p=(x^*,z^*)\), write the upper boundary locally as \(z=g(x)\). The formula extends smoothly on each orthant based at \(x^*\), by \(\Psi_z(p)>0\). Its slopes there are
\[
 \sigma_j^\pm=-\frac{\Psi_{x_j}(p)+\zeta d_j^\pm}{\Psi_z(p)}.
\]
Here \(d_j^\pm\) are the one-sided slopes of the crease term without \(\zeta\). At zero the slopes are \((-1,1)\). At \(x_1=\lambda\) they are \((1,2)\) and at \(x_1=-\lambda\) they are \((-2,-1)\). Each pair consists of distinct nonzero integers, and \(|\Psi_{x_j}|<\zeta/2\). Thus all the \(\sigma_j^\pm\) are nonzero and \(\sigma_j^+\ne \sigma_j^-\). Different orthants sharing a sign in coordinate \(j\) have the same \(j\)-slope at the vertex.

In the integral local to \(p\), regard the cutoff times \(e^{-iu\cdot w}\) as the amplitude. Integrate \(d+1\) times in \(z\) up to \(g(x)\). There is no lower endpoint contribution on the patch. Writing \(b_u(w)\) for the amplitude, the first boundary term is
\[
 -\frac1{i\Lambda}\int e^{-i\Lambda g(x)}b_u(x,g(x))\,dx .
\]
The later terms have \(O(\Lambda^{-2})\) or better, and the remaining bulk term is \(O(\Lambda^{-d-1})\). On an orthant write \(x_j=x_j^*+\varsigma_j v_j\), with \(\varsigma_j=\pm1\). The derivatives of \(\varpi(v)=g(x)\) at zero are \(\varsigma_j \sigma_j^{\varsigma_j}\), so Lemma~\ref{orthant} makes the boundary integrals \(O(\Lambda^{-m})\). Only the first is needed to leading order. Its amplitude at the vertex is \(e^{-iu\cdot p}\). Summing the leading coefficients over the orthants gives
\[
 \Lambda^{-d}c_p e^{-i(\Lambda e+u)\cdot p},\qquad
 c_p=-i^{-d}\prod_{j=1}^m\big((\sigma_j^+)^{-1}-(\sigma_j^-)^{-1}\big)\ne0.
\]
All remainders are \(O(\Lambda^{-d-1})\) uniformly on bounded \(u\). The antipodal cutoff gives the complex conjugate, so the leading polynomial after multiplication by \(\Lambda^d\) is \(2\re\sum_{p} c_p e^{-i(\Lambda e+u)\cdot p}\). Absorbing the phases of the nonzero coefficients into \(\vartheta_j\) gives the required real cosine model.
\end{proof}

\begin{proof}[Completion of the density proof]
Given a neighborhood of a symmetric body, Lemma~\ref{tips} constructs a
body in that neighborhood, after undoing the rotation, to which
Propositions~\ref{tipsexp} and~\ref{criterion} apply. Thus \(\N_d\) is
dense. It is open by Lemma~\ref{continuity}. A neighborhood now contains
a nonempty open subset of \(\N_d\). Both smooth positive-curvature
symmetric bodies and symmetric polytopes are dense by
Lemma~\ref{smooth} and its enclosing-polytope construction. Each class
therefore meets this smaller open set. No Fourier expansion of the smooth
body or polytope is needed.
\end{proof}

\section{Line profiles and the polar bound}\label{profiles}
For the upper bound, rescale each line through the origin by the support
value of \(K\) in that direction. We measure the resulting profiles using
the same radial integral in every direction. With \(b=|B|\), put, for
nonnegative \(H_0\) or whenever the integral converges absolutely,
\[
 \mathcal L(H_0)=\frac b{(2\pi)^d}\int_{\R^d} H_0(|\xi|)\,d\xi,\qquad
 \|v\|^2=\mathcal L(|v|^2).
\]
A profile \(v\) with \(v(|\xi|)=b^{-1}\widehat u(\xi)\), where \(u\) is radial, supported in \(B\), and square integrable, has \(\|v\|^2=b^{-1}\int_B|u|^2\) by Plancherel. The distinguished unit vector
\[
 \varphi(|\xi|)=\widehat{\ind_B}(\xi)/b
\]
represents evaluation at zero: \(\langle v,\varphi\rangle=v(0)\). This turns the condition \(v(0)=0\) into an orthogonality condition.

Normalize now in the dual way: let \(F=\widehat f\) with \(f\) real, even, continuous, supported in \(2K\), \(F\ge0\) and \(F(0)=1\). Among all such \(F\) one has
\begin{equation}\label{inf}
 \inf_F\frac{1}{(2\pi)^d}\int_{\R^d}F=\frac1{\T(2K)} .
\end{equation}
In fact, \((2\pi)^{-d}\int F=f(0)\) by inversion, and both sides are obtained by rescaling competitors with strictly positive integral. Competitors with zero integral do not affect the supremum. For \(\theta\in S^{d-1}\), define \(F_\theta(t)=F(t\theta/h(\theta))\). Using spherical probability rather than area measure gives exactly
\begin{equation}\label{polarcoords}
 \int \mathcal L(F_\theta)\,d\omega_K(\theta)=
 \frac{b}{(2\pi)^d}\int_{\R^d}F(\xi)\,d\xi,\qquad
 \int d\omega_K=|K^\circ|/b .
\end{equation}
Indeed the radial substitution \(r=t/h(\theta)\) cancels \(h^{-d}\) in the first identity. The radial function of the polar is \(1/h\) in the second. For \(\omega_K\)-almost every direction the corresponding line therefore has finite \(\mathcal L(F_\theta)\).

\begin{lemma}[A factor on one line]\label{line}
For each such line there is a complex entire function \(c\), the Fourier transform of an \(L^2\) function on \([-1,1]\), with \(c(0)=1\) and \(F_\theta(t)=|c(t)|^2\) for real \(t\). If \(c_e,c_o\) denote its even and odd parts, then
\begin{equation}\label{split}
 F_\theta(t)=|c_e(t)|^2+|c_o(t)|^2 .
\end{equation}
\end{lemma}
\begin{proof}
Projection in the direction \(\theta\), with the scaling in \(F_\theta\), gives the one-dimensional inverse transform
\[
 s\longmapsto h(\theta)\int_{\theta^\perp}f(h(\theta)s\theta+y)\,dy .
\]
It is continuous by compact support and dominated convergence, vanishes off \([-2,2]\) by the definition of \(h\), and is positive definite because its transform is nonnegative. Apply the one-dimensional Boas--Kac half-support theorem \cite{boas} in the form of \cite[Theorem~2.1(a)]{egr}. A continuous positive definite function vanishing for \(|s|\ge r_0\) is \(g*\widetilde g\) for some \(g\in L^2\) supported in \([-r_0/2,r_0/2]\). Continuity gives vanishing at the two endpoints here, so \(r_0=2\) applies, and Fourier transformation gives \(c=\widehat g\). The factor may be complex. Multiplying by a constant phase arranges \(c(0)=1\). Since \(F_\theta\) is even, average \(|c(t)|^2\) and \(|c(-t)|^2\) to obtain \eqref{split}.
\end{proof}
The factor on one line need not determine the factor on any other. We
will eliminate the factors before integration, leaving only \(F_\theta\)
and \(F_\theta''(0)\).

We must now interpret a line factor in the radial \(L^2\) norm in dimension \(d\). The even part extends radially. An odd part would be singular as a radial function at zero, so we attach the first spherical harmonic to it. This also explains the factor \(1/d\) in the odd moment estimate below.
\begin{lemma}[Even and odd lifts]\label{lift}
For an even Fourier transform \(a\) of a finite measure on \([-1,1]\), with \(\|a\|<\infty\), the function \(a(|\xi|)\) is the Fourier transform of an \(L^2\) function supported in \(B\). For an odd such transform \(c_o\), the same is true of \(c_o(|\xi|)\xi_1/|\xi|\), with its continuous value at the origin.
\end{lemma}
\begin{proof}
Use the complex bilinear dot product and let \(w^2=z\cdot z\). Parity makes \(a(w)\) and \(z_1c_o(w)/w\) unambiguous entire functions of \(z\in\C^d\), as is seen from the power series at zero. Writing \(z=x+iy\) gives
\[
 (\operatorname{Im}w)^2=\bigl(|z\cdot z|-|x|^2+|y|^2\bigr)/2
 \le |y|^2.
\]
Here \(|z\cdot z|\le\sum_j|z_j|^2=|x|^2+|y|^2\). The transforms of the finite measures are bounded by \(C e^{|\operatorname{Im}w|}\). For the quotient divide by \(w\) when \(|w|\ge1\), and use a uniform derivative bound when \(|w|\le1\). Thus both extensions have a bound \(C(1+|z|)e^{|\operatorname{Im}z|}\). The Paley--Wiener--Schwartz support theorem \cite[Theorem 7.3.1]{hormander} gives distributional inverse transforms supported in \(B\), whose support function is \(|\operatorname{Im}z|\). On real arguments both lifts are square integrable by hypothesis. Plancherel identifies their distributional inverses with \(L^2\) functions. The even lift is radial by uniqueness.
\end{proof}

\subsection*{The estimate without the correction}
\begin{lemma}[Consequence of the Bianchi--Kelly ball bound]\label{bkline}
For every origin-symmetric convex body \(K\),
\(\T(2K)\le b^2/|K^\circ|\).
\end{lemma}
\begin{proof} In the \(e^{-2\pi ix\cdot t}\) convention of \cite[\S4]{bk}, the quantity \(\eta(U)\) is the infimum of the integrals of a nonnegative integrable continuous function of value at least one at the origin whose Fourier transform vanishes off \(U\). Rescale to value one and set \(t=\xi/(2\pi)\) in \eqref{inf}. Fourier inversion, and reflection invariance of \(U\), give \(\eta(U)=1/\T(U)\). In particular \(\eta(2B)=1/b\) by dilation of the ball result in their Section~4. For every good direction the even entire function \(F_\theta\) has exponential type at most two, being the transform of the projected function in the proof of Lemma~\ref{line}. Its radial lift \(F_\theta(|\xi|)\) has inverse transform supported in \(2B\), by the degree-zero argument of Lemma~\ref{lift} with type two. It is nonnegative and integrable, with value one at zero. Applying the ball inequality to the lift in the rescaled frequency variables yields \(\mathcal L(F_\theta)\ge1\). Integration in \eqref{polarcoords} gives \(\T(2K)\le b^2/|K^\circ|\). \end{proof}
The next estimates keep the part of the mass that this application of the ball inequality discards.

\subsection{The cost of prescribing a second derivative}
Among unit-value even profiles the vector \(\varphi\) has least squared norm. Changing its second derivative therefore costs the square of a distance in a Hilbert space. The odd factor contributes to \(F_\theta''(0)\) through a squared first derivative, so its cost is linear in that contribution.
\begin{lemma}[Two moment costs]\label{moment}
Let \(a=\re c_e\) on the real axis in Lemma~\ref{line}, and \(v=a-\varphi\). Then
\begin{align}
 (d+2)^2|v''(0)|^2&\le\frac4{d(d+4)}\,\|v\|^2,\label{evenmom}\\
 |c_o'(0)|^2&\le\frac{\mathcal L(|c_o|^2)}{d(d+2)} .\label{oddmom}
\end{align}
\end{lemma}
\begin{proof}
The real part in the definition of \(a\) extends as \((c_e(z)+\overline{c_e(\bar z)})/2\), retaining the required Fourier support. Equation~\eqref{split} gives the finite norms. By Lemma~\ref{lift}, write \(v(|\xi|)=b^{-1}\widehat u(\xi)\) with radial \(u\) supported in \(B\). Let \(\mathbb E\) denote normalized integration over \(B\), \(X\) the coordinate vector. Since \(v(0)=0\), \(\mathbb E u=0\). Twice differentiating the transform, rotational symmetry gives
\[
 v''(0)=-\mathbb E[X_1^2u(X)]=-\tfrac1d\mathbb E\big[(|X|^2-\mathbb E|X|^2)u(X)\big].
\]
Polar coordinates give \(\mathbb E|X|^{2j}=d/(d+2j)\), hence \(\operatorname{Var}(|X|^2)=4d/((d+4)(d+2)^2)\). Apply Cauchy--Schwarz and \(\mathbb E|u|^2=\|v\|^2\). In particular \(\varphi''(0)=-1/(d+2)\).

For the odd lift write \(c_o(|\xi|)\xi_1/|\xi|=b^{-1}\widehat U(\xi)\) with \(U\) supported in \(B\). Differentiation in the first coordinate at zero gives \(c_o'(0)=-i\mathbb E[X_1U(X)]\). The mean of \(\theta_1^2\) over the sphere is \(1/d\), so Plancherel gives \(\mathbb E|U|^2=\mathcal L(|c_o|^2)/d\). Since \(\mathbb E X_1^2=1/(d+2)\), Cauchy--Schwarz proves \eqref{oddmom}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{polar}]
For one of the good lines put \(y=(d+2)|c_o'(0)|^2\). In \eqref{split} the imaginary part of \(c_e\) vanishes to order at least two, since \(c_e(0)=1\) is real and \(c_e\) is even. In \(|c_e|^2=(\re c_e)^2+(\operatorname{Im}c_e)^2\), the second summand is therefore \(O(t^4)\). Consequently
\[
 s:=-\tfrac{d+2}2F_\theta''(0)-1=-(d+2)v''(0)-y .
\]
Also \(v\perp\varphi\), so \(\|a\|^2=1+\|v\|^2\). Using both moment inequalities,
\[
 \mathcal L(F_\theta)-1\ge \|v\|^2+\mathcal L(|c_o|^2)
 \ge\tfrac{d(d+4)}4(s+y)^2+dy\ge\Phi_d(s).
\]
The values of \(s\) on different lines are determined by the same matrix:
take \(A=-(d+2)\nabla^2F(0)/2\). This Hessian exists because \(f\) has
compact support, and the chain rule gives
\(s=\theta^\top A\theta/h^2-1\). Thus both sides of the line inequality,
after \(y\) has been minimized out, are measurable without choosing the
factors measurably. Integrating by \eqref{polarcoords} and then minimizing
over \(A\) gives
\[
 \frac1{(2\pi)^d}\int F\ge\frac{|K^\circ|}{b^2}(1+\Delta(K)).
\]
Take the infimum and invert \eqref{inf}. This accounts for the denominator in \eqref{upper}.

It remains to justify the minimum and characterize its zero set. With \(C=d(d+4)/4\), the minimizer in \eqref{phi} is \(\max(0,-s-d/(2C))\), so
\begin{equation}\label{phiform}
 \Phi_d(s)=
 \begin{cases}
 Cs^2,&s\ge-d/(2C),\\
 -ds-d^2/(4C),&s\le-d/(2C).
 \end{cases}
\end{equation}
The transition at \(-2/(d+4)\) is where the unconstrained minimizing odd moment reaches its lower limit zero. The function is continuous, convex, nonnegative, vanishes only at zero and has a lower bound \(c|s|-C'\). The \(L^1(d\sigma)\)-norm of \(\theta^\top A\theta\) is a norm on the finite-dimensional space of symmetric matrices (a quadratic form vanishing on the sphere vanishes everywhere). Since \(h\) is bounded above and away from zero, the objective in \eqref{delta} tends to infinity with \(|A|\). It thus attains its minimum. A zero minimum forces \(\theta^\top A\theta=h^2\) on the whole sphere by continuity. The form is then positive definite, and the ellipsoid \(A^{1/2}B\) has precisely this support function. The converse follows from its support function. Its volume product equals \(b^2\) by change of variables, so both inequalities coincide there.
\end{proof}

\begin{remark}[Linear invariance of the correction]
One can read \(\Delta\) in any linear coordinates. The probability \(d\omega_K/\int d\omega_K\) is the distribution of the direction of a uniformly chosen point of \(K^\circ\). This follows directly by integrating \(r^{d-1}\) along its rays. Under \(L=MK\), \(M\) invertible, the polar is \(M^{-\top}K^\circ\), so this angular law is pushed forward by \(\theta\mapsto\eta=M^{-\top}\theta/|M^{-\top}\theta|\). On those directions \(h_L(\eta)=h_K(\theta)/|M^{-\top}\theta|\), and the simultaneous change \(A\mapsto MAM^\top\) gives
\[
 \frac{\eta^\top MAM^\top\eta}{h_L(\eta)^2}=\frac{\theta^\top A\theta}{h_K(\theta)^2}.
\]
This is a bijection of the admissible matrices in \eqref{delta}, proving \(\Delta(MK)=\Delta(K)\). In particular the shape correction vanishes on all linear images of \(B\), not just on the Euclidean ball in the chosen coordinates.
\end{remark}
\begin{remark}[Comparison with Banach--Mazur distance]
Let \(\delta_{\rm BM}=\inf\{a-1:E\subset K\subset aE,\ E\text{ a centered ellipsoid},\ a\ge1\}\).
For \(B\subset K\subset2B\) we have
\[
 c_d\,\delta_{\rm BM}^{d+1}\le\Delta(K)\le C_d\,\delta_{\rm BM}^2 .
\]
For the upper estimate insert the quadratic form \(h_E^2\) into \eqref{delta}. Its relative error is at most \(2(a-1)\), and \(y=0\) in \eqref{phi} gives a quadratic cost.

For the lower estimate let \(A\) minimize \eqref{delta}. Its norm is bounded in terms of \(d\), by the linear lower bound on \(\Phi_d\), comparison with \(A=0\) and the norm equivalence used above. Hence
\(w(\theta)=\theta^\top A\theta/h_K(\theta)^2-1\) is bounded and Lipschitz with dimensional constants, since \(1\le h_K\le2\) and \(h_K\) is \(2\)-Lipschitz. On this bounded range \(\Phi_d(w)\ge c_d w^2\).
If \(M_*=\|w\|_\infty>0\), a spherical cap of radius \(c_d M_*\) about a maximizing point of \(|w|\) has \(|w|\ge M_*/2\). Its normalized weight is at least \(c'_d M_*^{d-1}\). Thus \(\Delta(K)\ge c''_d M_*^{d+1}\).
For \(M_*<1/2\), the ellipsoid with squared support function \(\theta^\top A\theta/(1+M_*)\) gives \(\delta_{\rm BM}\le\sqrt{(1+M_*)/(1-M_*)}-1\le C M_*\). Otherwise use \(\delta_{\rm BM}\le1\). This comparison loses information about the distribution of errors across directions. The exponent in the lower bound comes from the cap estimate and need not be sharp.
\end{remark}

\section{A comparison using finitely many moments}\label{compatible}

We prove the global estimate in Theorem~\ref{shape} first. Its path assertions require the comparison in Lemma~\ref{compare} and are proved in Section~\ref{paths}.
Throughout this section \(I=\int f\) for a real competitive function \(f\).

\begin{proof}[Proof of the global estimate]
The unit vector \(\varphi\) represents evaluation at zero on every rescaled line. We use its absolute value to compare both transforms with the same function. In \(L^2(d\xi/(2\pi)^d)\) let
\[
 U=\sqrt{\widehat f},\qquad U_0=\sqrt{\widehat C_K},\qquad
 \Omega(\xi)=|\varphi(h_K(\xi))|.
\]
Inversion gives \(\|U\|_2=\|U_0\|_2=1\), and \eqref{polarcoords} gives \(\|\Omega\|_2^2=|K^\circ|/b^2\). With \(F=\widehat f/I\) and \(a=\re c_e\) from Lemma~\ref{moment}, we have \(\sqrt{F_\theta}\ge |a|\) and \(\langle a,\varphi\rangle=1\). Integrating on the lines gives
\[
 \langle U,\Omega/\|\Omega\|_2\rangle\ge\sqrt I\,\|\Omega\|_2\ge\sqrt{p(K)} .
\]
The same holds for \(U_0\). For real unit vectors \(u,v\), factoring the difference of squares gives
\(\|u^2-v^2\|_1\le\|u-v\|_2\|u+v\|_2=2\sqrt{1-\langle u,v\rangle^2}\).
Apply this twice with \(v=\Omega/\|\Omega\|_2\), then use Fourier inversion.
\end{proof}

\subsection{The cancellation}
Assume \(\frac12 B\subset K\subset 2B\). Write
\[
 \Theta_K=\widehat{\ind_K}/|K|,\qquad
 \psi_{K,\theta}(t)=\Theta_K(t\theta/h_K(\theta)).
\]
Let \(\mathcal H\) be the real Hilbert space of profiles \(b^{-1}\widehat u\) of real radial \(L^2\) functions supported in \(B\), with the norm of Section~\ref{profiles}. The notation identifies a radial transform with its even restriction to a line. By the projection argument and Lemma~\ref{lift}, \(\psi_{K,\theta}\in\mathcal H\) almost everywhere. For an even real \(V\in C_c^\infty(\inter(\frac12 B))\) of integral zero, write \(v_{K,\theta}(t)=\widehat V(t\theta/h_K(\theta))\). Polar coordinates and Plancherel give
\begin{equation}\label{cancel}
 \int\|\psi_{K,\theta}\|^2d\omega_K=\frac b{|K|},\qquad
 \int\langle\psi_{K,\theta},v_{K,\theta}\rangle d\omega_K
 =\frac b{|K|}\int_K V=0 .
\end{equation}
The second identity holds for a single \(V\) used in every direction. Our line factors come with no such consistency. We next isolate the part of them for which we can arrange it.

Let \(\mathcal P_r\subset\mathcal H\) correspond to \(u(x)=\ind_B(x)q(|x|^2)\), with \(\deg q\le r\). For \(P\in\mathcal P_r\), the pairing \(\langle P,u_0\rangle\) with a profile \(u_0\) is a linear combination of the numbers \(u_0^{(2j)}(0)\), \(0\le j\le r\). Indeed, differentiation pairs the representing function with \((-1)^jx_1^{2j}\), whose average on each sphere is a nonzero multiple of \(|x|^{2j}\). In particular
\begin{equation}\label{finite}
 |\langle P,u_0\rangle|\le C_{d,r}\|P\|\max_{0\le j\le r}|u_0^{(2j)}(0)|.
\end{equation}
We shall approximate the indicator profiles by these finite-dimensional spaces. The comparison allows a second body \(L\), since later we will know the expansion for a polynomial approximation to the deformation but need the estimate for the original body.

\begin{lemma}\label{compare}
Let \(K,L\) both lie between \(\frac12 B\) and \(2B\). For a measurable family \(P_\theta\in\mathcal P_r\) put
\begin{align*}
 \eta_X^2&=\int\|\psi_{X,\theta}-P_\theta\|^2\,d\omega_X\quad(X=K,L),\\
 \tau&=\sup_\theta\|P_\theta-\varphi\|,\qquad
 \varepsilon=\eta_L+\tau\|h_K-h_L\|_\infty .
\end{align*}
There is a constant \(C_*=C_*(d,r)\) such that, for sufficiently small \(\tau,\varepsilon\) depending only on \(d,r\), the quantity \(\mathcal E=4\eta_K^2+C_* \varepsilon^2\) satisfies
\begin{equation}\label{comparevalue}
 0\le b/|K|-b/\T(2K)\le \mathcal E,\qquad
 d_K(f)\le C_d(\sqrt{\mathcal E}+\mathcal E)
\end{equation}
for every competitive \(f\).
\end{lemma}

The coefficient of \(\eta_K^2\) is independent of \(r\). This matters when we first take a limit in the deformation parameter and only afterwards increase the polynomial degree.

\begin{proof}
Take \(F=\widehat f/I\). The expression
\[
 Z=\frac{F-\Theta_K^2}{2\Theta_K}
\]
is real analytic near zero, even and zero at zero. We need this quotient only in a neighborhood of zero, where \(\Theta_K(0)=1\) guarantees a nonvanishing denominator. Its numerator is the discrepancy we want to bound. Dividing by twice the indicator profile extracts the linear part of that discrepancy on each line. Let \(\mathcal J\) be its Taylor polynomial through order \(2r\), with Euclidean coefficient norm \(|\mathcal J|\).

\paragraph{One function for all directions.}
There is a \(V\) as in \eqref{cancel} with Fourier Taylor polynomial \(\mathcal J\) and \(\|V\|_2\le C_{d,r}|\mathcal J|\). Indeed, multiply an unknown even polynomial of degree at most \(2r\) by a fixed even smooth nonnegative bump supported inside \(\frac12 B\) and positive on a smaller ball. The moment matrix for monomials of even total degree through \(2r\) is positive definite, since its quadratic form integrates a polynomial square. Invert it, accounting for the Fourier signs and factorials. The constant term prescribes \(\int V=0\).

\paragraph{The error on a line.}
Suppress \(\theta\), write \(\psi=\psi_{K,\theta}\), \(v=v_{K,\theta}\), and choose \(a=\re c_e\) as before. Set
\[
 u=a-\psi,\qquad R=F_\theta-a^2+u^2,\qquad \nu_\theta=\mathcal L(R).
\]
Then \(R\ge u^2\), \(\nu_\theta\ge\|u\|^2\), and
\begin{equation}\label{linearize}
 F_\theta-\psi^2=2\psi u+R,\qquad Z(t\theta/h_K(\theta))=u(t)+R(t)/(2\psi(t)).
\end{equation}
The second identity is valid near \(t=0\), since \(\psi(0)=1\). The derivatives of \(R\) through order \(2r\) at zero are bounded by \(C_{d,r}\nu_\theta\). To see this, \(R\) is the Fourier transform of a finite measure on \([-2,2]\), by the support of the line factors. Thus \(R=R*k\) for a Schwartz function \(k\) whose transform equals one there. Continuity and the weighted integral give \(R\in L^1(\R)\). Now
\[
 \|R\|_\infty\le\|k\|_\infty\|R\|_1,\qquad
 \|R\|_1\le 2t_0\|R\|_\infty+C_d t_0^{1-d}\nu_\theta .
\]
Choose \(t_0>0\) small enough to absorb the first term and differentiate the convolution. The derivatives of \(1/\psi\) at zero are uniformly bounded to each fixed order because \(\psi\) is the transform of a probability measure on \([-1,1]\).

The derivatives of \(v\) agree with those of the left side of the second identity in \eqref{linearize} through order \(2r\). The derivatives of \(u-v\) therefore coincide with those of \(-R/(2\psi)\) to this order. Moreover, \(\langle\varphi,u-v\rangle=u(0)-v(0)=0\). Applying \eqref{finite} to \(P_\theta-\varphi\) gains the small factor \(\tau\) and gives
\[
 |\langle P_\theta,u-v\rangle|\le C_{d,r}\tau \nu_\theta .
\]
Let \(\Gamma_\theta\) be the largest absolute derivative of \(Z(t\theta/h_K(\theta))\) at zero through order \(2r\). We have
\begin{equation}\label{jets}
 \Gamma_\theta\le C_{d,r}(\sqrt{\nu_\theta}+\nu_\theta),\qquad
 |\mathcal J|\le C_{d,r}\int\Gamma_\theta\,d\omega_K .
\end{equation}
The first bound follows from \eqref{linearize}. Cauchy--Schwarz bounds each moment of the representative of \(u\) by \(C_{d,r}\sqrt{\nu_\theta}\), and the quotient involving \(R\) contributes at most \(C_{d,r}\nu_\theta\). For the second, the spherical \(L^1\) norm is a norm on homogeneous polynomials of each fixed degree, and \(1/2\le h_K\le2\).

\paragraph{Averaging the linear term.}
By \eqref{linearize}, with \(z_\theta=\|\psi-P_\theta\|\),
\[
 \mathcal L(F_\theta-\psi^2)\ge
 2\langle P_\theta,v\rangle+(1-C_{d,r}\tau)\nu_\theta-2z_\theta\sqrt{\nu_\theta} .
\]
The integral of the pairing against \(\omega_K\) has absolute value at most \(C_{d,r}\varepsilon|\mathcal J|\). Indeed, using \(L\) in place of \(K\) in both the argument of \(\widehat V\) and the measure, \eqref{cancel} and Cauchy--Schwarz give \(C_{d,r}\eta_L|\mathcal J|\). To change back, subtract \(\varphi\) from \(P_\theta\) and use the finite moment representation. Every derivative of order \(2j\) contributes a factor \(h^{-d-2j}\), Lipschitz on \([1/2,2]\). The change is therefore bounded by \(C_{d,r}\tau\|h_K-h_L\|_\infty |\mathcal J|\).

We absorb the error before integrating. Our directionwise choice of a factor need not depend measurably on the direction, whereas \(\Gamma_\theta\) is determined by \(F\) alone. By \eqref{jets} choose \(c_0=c_0(d,r)\) large enough that \(2\langle P_\theta,v\rangle+c_0\varepsilon\Gamma_\theta\) has nonnegative integral. For small \(\tau,\varepsilon\), the coefficient of \(\nu_\theta\) remaining after subtraction of \(c_0\varepsilon\Gamma_\theta\) is at least \(3/4\). Keep \(\nu_\theta/4\) and use
\((2z_\theta+C_{d,r}\varepsilon)\sqrt{\nu_\theta}\le \nu_\theta/2+4z_\theta^2+C'_{d,r}\varepsilon^2\).
It follows that
\[
 \mathcal R_\theta=\mathcal L(F_\theta-\psi^2)-2\langle P_\theta,v\rangle
 -c_0\varepsilon\Gamma_\theta+4z_\theta^2+C'_{d,r}\varepsilon^2\ge \nu_\theta/4 .
\]
The left side is measurable and independent of the factor. Fix \(C_*=2^d C'_{d,r}\) in the statement, since \(\int d\omega_K\le2^d\). Integration using \eqref{polarcoords} and \eqref{cancel} now gives
\[
 0\le\int \mathcal R_\theta\,d\omega_K\le b/I-b/|K|+\mathcal E\le \mathcal E .
\]
Taking the supremum over \(I\) proves the first assertion. For the second use
\(\mathcal L(|F_\theta-\psi^2|)\le4\|\psi\|\sqrt{\mathcal R_\theta}+4\mathcal R_\theta\)
from \eqref{linearize}. Integrating and restoring the normalization gives
\[
 d_K(f)\le(4I/b)\bigl(\sqrt{b\mathcal E/|K|}+\mathcal E\bigr)+I/|K|-1 .
\]
The last term is at most \(I\mathcal E/b\), and \(I\le |2K|\le4^db\).
\end{proof}

\section{Deformations of a ball}\label{paths}
We now prove the approximation assertions needed in Lemma~\ref{compare}. The choice of scale on each line is important. It fixes both extreme heights of the boundary at \(\pm1\). As a result, differentiating in the deformation parameter does not spoil decay at high frequency.

\begin{lemma}\label{tay}
Under \eqref{polyshape}, for each \(k\ge1\) there is a finite \(r\) such that, uniformly in \(\theta\),
\[
 \psi_{K_s,\theta}=\varphi+\sum_{j=1}^k s^j P_{j,\theta}
          +O_{\mathcal H}(|s|^{k+1}),\qquad P_{j,\theta}\in\mathcal P_r .
\]
The coefficients are continuous families of profiles.
\end{lemma}
\begin{proof}
Put \(h_s=h_{K_s}\), \(X_s(\omega)=h_s\omega+\nabla_S h_s\) and \(M_s=\nabla_S^2h_s+h_s I\) on the tangent space at \(\omega\). For small \(s\), \(M_s\) is uniformly positive. The homogeneous extension of \(h_s\) has gradient \(X_s\) on the sphere, with tangential derivative \(M_s\). Thus \(X_s\) parametrizes the boundary by its outer normal and the area element is \(\det M_s\,dS\), with \(dS\) spherical area. Indeed convexity follows from the nonnegative Hessian of the extension off zero and positivity on opposite rays. The supporting-plane inequality gives the supporting point, unique by differentiability, and strict positivity on tangent spaces excludes a common point for distinct normals. In particular small polynomial perturbations as in \eqref{polyshape} are support functions. The volume is \(\frac1d\int h_s\det M_s\,dS\).

The divergence theorem in direction \(\theta\) gives, for \(t\ne0\),
\begin{equation}\label{boundary}
 \psi_{K_s,\theta}(t)=\frac{ih_s(\theta)}{t|K_s|}
 \int_{S^{d-1}}(\theta\cdot\omega)\det M_s(\omega)
 e^{-itq_s(\omega)}\,dS(\omega),\qquad
 q_s=\frac{\theta\cdot X_s(\omega)}{h_s(\theta)} .
\end{equation}
The proof has two parts. First we show that the Taylor expansion is valid in the weighted norm, uniformly over all directions. Then we identify the coefficients. The first part uses smoothness and positive curvature. Only the second uses the polynomial hypothesis.

\medskip\noindent
\textit{Claim 1. For \(0\le j\le k+1\), uniformly in \(\theta\) and small \(s\),}
\begin{equation}\label{uniformdecay}
 \big|\partial_s^j\psi_{K_s,\theta}(t)\big|
       \le C_k(1+|t|)^{-(d+1)/2}.
\end{equation}
At low frequencies the apparent singularity in \eqref{boundary} is removable. The integral of the normal component over the boundary is zero by the divergence theorem. We may therefore replace the exponential divided by \(t\) by
\[
 (e^{-itq_s}-1)/t=-iq_s\int_0^1 e^{-iutq_s}\,du .
\]
All the required derivatives are bounded for \(|t|\le1\), including at zero.

For high frequencies the issue is that differentiating the exponential costs a factor of \(t\). The normalization by \(h_s(\theta)\) compensates for this loss. Indeed, writing \(\Pi_\omega=I-\omega\omega^\top\), we have
\[
 \nabla_S q_s(\omega)=M_s(\omega)\Pi_\omega\theta/h_s(\theta),
 \qquad q_s(\pm\theta)=\pm1 .
\]
Thus the only critical points are the two poles. The gradient has size comparable to the distance to the nearer pole, with uniform comparison constants. The value and gradient at each pole are independent of \(s\). Consequently \(\partial_s^a q_s\) vanishes to order at least two at both poles whenever \(a\ge1\).

Write \(n=d-1\). Differentiation \(j\) times in \eqref{boundary} gives a finite sum of terms of the form
\begin{equation}\label{diffpiece}
 t^{p-1}\int_{S^{d-1}} e^{-itq_s(\omega)}
    a_s(\omega)\prod_{\nu=1}^{p}\partial_s^{i_\nu}q_s(\omega)\,dS(\omega),
 \qquad i_\nu\ge1,\quad \sum_\nu i_\nu\le j .
\end{equation}
Here \(a_s\) absorbs the numerical constants and the differentiated prefactors. Its derivatives of each fixed order are bounded uniformly, and \(p=0\) is allowed. Off fixed small caps about the poles, repeated integration by parts gives \(O_N(|t|^{p-1-N})\) with smooth cutoffs, since the gradient is bounded below there.

In either cap use coordinates
\(\omega=z\pm\sqrt{1-|z|^2}\,\theta\), \(z\in\theta^\perp\).
Choose a smooth cutoff \(\chi\) equal to one on the unit ball and zero outside the ball of radius two. For a fixed small \(\rho_0\) the cap cutoff \(\chi(z/\rho_0)\) is the telescoping sum, away from the origin, of
\(\chi(z/\rho)-\chi(2z/\rho)\) over \(\rho=2^{-a}\rho_0\), \(a=0,1,\ldots\).
On one such annulus put \(z=\rho w\) and write
\[
 q_s(\omega(\rho w))=q_s(\omega(0))+\rho^2 q_{s,\rho}(w).
\]
On \(1/2\le |w|\le2\), all derivatives of \(q_{s,\rho}\) of any fixed order are bounded, and \(|\nabla_w q_{s,\rho}|\ge c>0\). For orders zero and one the upper bounds follow by Taylor expansion at zero. For order \(l\ge2\) the chain rule contributes \(\rho^{l-2}\). The lower bound follows from \(|\nabla_S q_s|\asymp\rho\) and the uniform bounds on the chart and its inverse. The same upper bounds apply to \(\rho^{-2}\partial_s^{i_\nu}q_s(\omega(\rho w))\) by the double vanishing proved above. Rotation of a fixed chart preserves all these estimates.

After removing a constant phase, the annular contribution has the form
\[
 t^{p-1}\rho^{n+2p}\int e^{-it\rho^2q_{s,\rho}(w)}
                          a_{s,\rho}(w)\,dw ,
\]
where the amplitude includes the cutoff and area density and is uniformly smooth on the fixed annulus. For \(T=t\rho^2\), the operator
\[
 \frac{1}{-iT}\frac{\nabla q_{s,\rho}}{|\nabla q_{s,\rho}|^2}\cdot\nabla
\]
fixes the exponential. Transferring it \(N\) times to the compactly supported amplitude costs at most \(C_N |T|^{-N}\) in integral norm. Together with the absolute bound this gives
\[
 C_N|t|^{p-1}\rho^{n+2p}(1+|t|\rho^2)^{-N}.
\]
The small annuli \(\rho\le |t|^{-1/2}\) contribute at most
\(C|t|^{p-1}|t|^{-(n+2p)/2}\) by a geometric sum. On larger annuli the sum is bounded by
\[
 C_N |t|^{p-1-N}\sum_{\rho>|t|^{-1/2}}\rho^{n+2p-2N}
 \le C'_N |t|^{-1-n/2}
\]
when \(2N>n+2p\). Both exponents are independent of \(p\), proving \eqref{uniformdecay}.

\medskip\noindent
\textit{Claim 2. The Taylor remainder through degree \(k\) has norm \(O(|s|^{k+1})\), uniformly in \(\theta\).}
Taylor's formula with integral remainder and Claim 1 bound its absolute value at \(t\) by \(C_k |s|^{k+1}(1+|t|)^{-(d+1)/2}\). Its squared norm is therefore at most
\[
 C'_k |s|^{2k+2}\int_0^\infty t^{d-1}(1+t)^{-d-1}\,dt .
\]
The integral converges. The profiles themselves belong to \(\mathcal H\) by Lemma~\ref{lift} and Claim 1. The same majorant gives continuity of the Taylor coefficients in the weighted norm by dominated convergence. We next identify their representatives in the ball.

\medskip\noindent
\textit{Claim 3. All Taylor coefficients through degree \(k\) belong to one space \(\mathcal P_r\), with \(r\) independent of \(\theta\).}
At \(s=0\) the phase is \(y=\theta\cdot\omega\). The amplitude in \eqref{diffpiece}, including the product, is polynomial in \(\omega\). Indeed, spherical differentiation of a polynomial restriction uses the projection \(\Pi_\omega\). For a polynomial extension \(P\), its spherical Hessian on the tangent space is the restriction of
\[
 \Pi_\omega(\nabla^2P)\Pi_\omega-(\omega\cdot\nabla P)\Pi_\omega .
\]
Adjoining \(\omega\omega^\top\) to the tangential matrix of \(M_s\) extended by zero in the normal direction gives its determinant by an ordinary ambient determinant. The remaining denominators \(h_s(\theta)\) and \(|K_s|\) are independent of \(\omega\). Thus the degrees are bounded in terms of the given polynomials and \(k\).

Average this polynomial amplitude over the latitude
\(\omega=y\theta+\sqrt{1-y^2}\,\zeta\), with \(\zeta\) uniform on the unit sphere in \(\theta^\perp\). In dimension two this is the average over two points. Odd powers of \(\zeta\) disappear and each power \(2l\) produces a factor \((1-y^2)^l\). The average is therefore a polynomial \(A(y)\). With \(\beta=(d-3)/2\), the latitude area formula reduces \eqref{diffpiece}, up to a constant, to
\[
 t^{p-1}\int_{-1}^1 e^{-ity}(1-y^2)^\beta A(y)\,dy .
\]
Near either endpoint the distance to the corresponding pole is comparable to \(\sqrt{1-y^2}\). The \(p\) factors with double zeros give \(|A(y)|\le C(1-y^2)^p\). Hence both endpoint roots have multiplicity at least \(p\), and \(A(y)=(1-y^2)^p A_0(y)\) for a polynomial \(A_0\).

We want the weight of a slice of the ball, namely \((1-y^2)^{\beta+1}\). When \(p\ge1\), transfer \(p-1\) derivatives from the exponential to the weight and polynomial. Each derivative lowers the exponent by one, since
\[
 \frac{d}{dy}[(1-y^2)^a Q(y)]
 =(1-y^2)^{a-1}[(1-y^2)Q'(y)-2ayQ(y)] .
\]
The exponent starts at \(\beta+p\) and ends at \(\beta+1>0\). All boundary terms vanish, even for \(d=2\), and the powers of \(t\) cancel.

When \(p=0\), the differentiated prefactor is odd in \(\omega\) because the surface area density is even and the normal component is odd. Thus \(A(y)=yQ(y^2)\). A primitive vanishing at \(-1\) is
\[
 -\tfrac12\int_0^{1-y^2} u^\beta Q(1-u)\,du .
\]
It vanishes also at \(1\) and equals \((1-y^2)^{\beta+1}\) times a polynomial. Integrating by parts once cancels \(1/t\). All identities extend to zero by continuity.

Since the original profiles are real and even, we can take the real even part of the resulting densities. It remains to realize each density by a radial polynomial on \(B\). The slice at first coordinate \(y\) of \(\ind_B(x)|x|^{2l}\) has integral
\[
 (1-y^2)^{\beta+1}
 \int_{B_{d-1}}\bigl(|z|^2+y^2(1-|z|^2)\bigr)^l\,dz .
\]
The polynomial factor has degree \(2l\) and leading coefficient
\(\int_{B_{d-1}}(1-|z|^2)^l\,dz>0\). Successive subtraction of the leading term thus represents every even polynomial of degree at most \(2r\) using \(0\le l\le r\). Taking \(2r\) at least the largest degree obtained above proves Claim 3 and completes the proof.
\end{proof}

\begin{proof}[Polynomial paths in Theorems~\ref{flat} and~\ref{shape}]
Use \(K=L=K_s\) in Lemma~\ref{compare} and take \(P_\theta\) to be the Taylor sum through order \(k\). Then \(\tau=O(|s|)\) and \(\eta_K=\varepsilon=O(|s|^{k+1})\). Hence \(G(K_s)=O(|s|^{2k+2})\) and \(d_{K_s}(f)=O(|s|^{k+1})\), since \(\T(2K_s)/b\) stays bounded. Each \(k\) is fixed before taking the limit. No convergence of the infinite Taylor series is needed. For \(h_s=1+s\cos(4\theta)\) the area formula \(\frac12\int_0^{2\pi}h_s(h_s+h_s'')\,d\theta\) gives the example in the introduction.
\end{proof}

\subsection{Passing to a differentiable path}
Write \(\overline v=\int v\,d\sigma\) and \(\|a\|_*^2=\int\|a_\theta\|^2d\sigma\). The preceding proof used many derivatives to obtain uniform decay. For a \(C^1\) path we use a volume identity to compute the squared error instead.

\begin{lemma}\label{variation}
Suppose \(h_{K_s}=1+u_s\) with \(u_s=sg+o(s)\) in \(C^1\). Define
\[
 \mathcal Q(g)=\frac d2\overline{|\nabla_Sg|^2}
           -d^2\bigl(\overline{g^2}-(\overline g)^2\bigr).
\]
For an even polynomial restriction \(p\), let \(P_p\) be the first profile coefficient in Lemma~\ref{tay} for support function \(1+sp\). Then
\[
 \|\psi_{K_s}-\varphi-sP_p\|_*^2=s^2\mathcal Q(g-p)+o_p(s^2).
\]
\end{lemma}
\begin{proof}
First take \(p=0\). By \eqref{cancel} and evaluation at zero, the squared norm with \(d\omega_{K_s}\) replacing \(d\sigma\) is exactly
\[
 b/|K_s|-\overline{(1+u_s)^{-d}} .
\]
The two weights differ by a relative \(O(|s|)\). To expand the volume let \(\rho_s\) be the radial function of \(K_s\). Uniformly in direction,
\[
 \rho_s(\theta)=\min_{\theta\cdot\omega>0}
 \frac{1+u_s(\omega)}{\theta\cdot\omega}
 =1+u_s(\theta)-\tfrac12|\nabla_S u_s(\theta)|^2+o(s^2).
\]
Indeed comparison with \(\omega=\theta\) bounds \(1-\theta\cdot\omega\) at a minimizer by \(C|s|\) times the angular distance. Thus the distance is \(O(|s|)\). In tangent coordinates \(z\) on that scale, the nonconstant terms are \(\nabla_Su_s\cdot z+|z|^2/2+o(s^2)\), uniformly by \(C^1\) convergence of \(u_s/s\). Minimizing gives the formula. Consequently
\[
 \frac{|K_s|}{b}=1+d\overline{u_s}+\frac{d(d-1)}2\overline{u_s^2}
 -\frac d2\overline{|\nabla_Su_s|^2}+o(s^2).
\]
Invert this expression and subtract the expansion of \(\overline{(1+u_s)^{-d}}\). The linear terms cancel before any replacement of \(u_s\) by \(sg\), leaving \(s^2\mathcal Q(g)+o(s^2)\).

For the cross term, \(s^{-1}\langle\psi_{K_s}-\varphi,P_p\rangle_*\) has a limit linear and continuous in \(g\) for the \(C^1\) norm. Indeed by \eqref{finite} and its moment representation we need only differentiate finitely many quantities
\[
 \frac{\int_{K_s}(x\cdot\theta)^{2j}\,dx}{|K_s|h_{K_s}(\theta)^{2j}} .
\]
In polar coordinates the numerator is the integral of
\((\omega\cdot\theta)^{2j}\rho_s(\omega)^{d+2j}/(d+2j)\) against area measure. Its first variation is uniform in \(\theta\) and linear in \(g\), as is that of the denominator. For polynomial \(g\) the limit is \(\langle P_g,P_p\rangle_*\) by Lemma~\ref{tay}. The first derivative in \eqref{boundary} is linear in \(g\), and the case just proved gives \(\|P_g\|_*^2=\mathcal Q(g)\). Polarization identifies the limit as the bilinear form of \(\mathcal Q\) on \(g,p\).

Even polynomials are dense in even \(C^1\) on the sphere. Extend radially with a smooth cutoff away from zero, convolve with a narrow Gaussian and approximate the resulting entire function and its first derivatives on a compact neighbourhood by Taylor polynomials. Symmetrize the approximants. Continuity now identifies the cross term for all \(g\), proving the lemma.
\end{proof}

The kernel of \(\mathcal Q\) has a geometric interpretation. Removing the mean of \(g\) leaves only even spherical harmonics of degrees \(l\ge2\). Their eigenvalues \(l(l+d-2)\) for \(-\Delta_S\) start at \(2d\), so \(\mathcal Q(g)\ge0\) with equality precisely for constants plus harmonics of degree two. These are exactly the restrictions of quadratic forms. They arise as first variations of \(h_s(\theta)=|(I+sA)\theta|\) with \(A\) symmetric, as one expects from equality on ellipsoids.

\begin{proof}[Completion of Theorems~\ref{flat} and~\ref{shape}]
Fix \(p\), use \(L_s\) with support function \(1+sp\), and set \(P_\theta=\varphi+sP_{p,\theta}\). Lemma~\ref{tay} gives \(\eta_{L_s}=O_p(s^2)\) and \(\tau=O_p(|s|)\), so \(\varepsilon=O_p(s^2)\). Lemma~\ref{variation} gives \(\eta_{K_s}^2=s^2\mathcal Q(g-p)+o_p(s^2)\) since the weights tend uniformly to one. In \eqref{comparevalue} we thus have
\[
 \limsup_{s\to0} \mathcal E/s^2\le 4\mathcal Q(g-p).
\]
Only now let \(p\to g\) in \(C^1\). This proves both path assertions. The argument works along sequences as well. If \eqref{near} failed, take a violating sequence with \(s=\|h_K-1\|_{C^2}\to0\). The normalized differences \((h_K-1)/s\) are bounded in \(C^2\), hence have a subsequence converging in \(C^1\). The path estimate on that subsequence gives a contradiction. Linear invariance follows from Lemma~\ref{continuity}.
\end{proof}

\section{Sampling measures and the equality cases}\label{sampsec}
Gabardo~\cite{gabtalk} announced a characterization of Tur\'an domains by special Parseval frames of weighted exponentials. Here we allow arbitrary positive measures and keep track of the precise largest atom. The existence argument is a reformulation of the Euclidean duality theorem of Kolountzakis, Lev and Matolcsi~\cite{klm}.

An exact sampling measure for \(L^2(K)\) is a positive Borel measure \(\mu\) on the frequency space such that, with zero extension,
\begin{equation}\label{parseval}
 \int|\widehat g|^2\,d\mu=\int_K|g|^2\qquad (g\in L^2(K)).
\end{equation}
For Lebesgue measure in this normalization take \(d\mu=(2\pi)^{-d}d\xi\). For a countable weighted sum of point masses, this is the Parseval identity for weighted exponentials. A single modulated indicator in \eqref{parseval} shows that every atom has mass at most \(1/|K|\). The improvement when \(\T(2K)>|K|\) is as follows.

\begin{proposition}\label{sampling}
If \(\mu\) satisfies \eqref{parseval}, then \(\mu(\{\xi_0\})\le1/\T(2K)\) for every \(\xi_0\).
\end{proposition}
\begin{proof}
The sampling identity applies directly to squares of transforms. We need it for every positive definite test, even when a half-support factorization is unavailable. Polarization allows us to split the test in physical space and use different translations on different pieces.

Modulating \(g\) translates the measure, so take \(\xi_0=0\). Let \(f\) be an admissible test with support compactly inside \(2K\). Cover that support by finitely many sets \(\inter K-z_j\) with \(z_j\in\inter K\). For a point \(t\) one may take \(z_j=-t/2\). A subordinate partition gives \(f=\sum f_j\) with each summand compactly supported in its assigned set. Dilate the window \(\kappa_0\) from \eqref{window} by setting \(\rho_a(x)=a^{-d}\kappa_0(x/a)\) for \(a>0\). These even nonnegative functions have integral one and support shrinking to the origin as \(a\downarrow0\). Moreover, \(\widehat{\rho_a}(\xi)=W(a\xi)\ge0\). For small \(a\), the two functions \(f_j(\cdot-z_j),\rho_a(\cdot-z_j)\) are supported in \(K\). When we polarize \eqref{parseval} for these functions, the phases from their common translation cancel. Sum over \(j\) to find
\[
 \mu(\{0\})\widehat f(0)\le
 \int\widehat f(\xi)\widehat\rho_a(\xi)\,d\mu(\xi)
 =\int f(x)\rho_a(x)\,dx\longrightarrow f(0)=1 .
\]
The integrals of the individual products exist by the polarized isometry and Cauchy--Schwarz. The inequality uses positivity of both factors after summation and \(\widehat\rho_a(0)=1\). Lemma~\ref{continuity} permits taking the full supremum.
\end{proof}

\begin{corollary}
If \(K\) is spectral, then \(\T(2K)=|K|\). If \(K\in\N_d\), no exact sampling measure of \(K\) has an atom of mass \(1/|K|\).
\end{corollary}
\begin{proof}
This gives an alternative proof of the spectral-domain theorem of Kolountzakis and Révész \cite{kr}. Let \(\Sigma\) be a spectrum in angular frequencies. Parseval's identity
for the normalized exponentials gives \eqref{parseval} with
\(\mu=|K|^{-1}\sum_{\lambda\in\Sigma}\delta_\lambda\).
Each atom has mass \(1/|K|\), so Proposition~\ref{sampling} gives
\(\T(2K)\le |K|\). Equation~\eqref{auto} gives the reverse inequality.
For \(K\in\N_d\) the bound on each atom is strictly less than \(1/|K|\).
\end{proof}
More generally, if an atom does have mass \(1/|K|\) at \(\xi_0\), testing \eqref{parseval} on a modulated \(\ind_K\) shows that all the remaining mass is supported where \(\widehat{\ind_K}(\xi-\xi_0)=0\).

\subsection*{Attainment of the maximal atom}
The sharp atom bound follows from the strong duality and existence
theorems of Kolountzakis, Lev and Matolcsi
\cite[Theorems~4.7 and~4.9]{klm}. Set \(U=\inter(2K)\). It is bounded,
is symmetric about the origin, and contains the origin. Convexity gives
both a continuous local graph for its boundary and boundary measure zero,
as required in \cite[Section~4.1]{klm}. In their \(e^{-2\pi ix\cdot t}\)
convention there is an extremal distribution \(\alpha\) equal to
\(\delta_0\) on \(U\), whose Fourier transform \(\nu\) is a positive
measure with \(\nu(\{0\})=1/\T(2K)\).

Let \(\mu\) be the pushforward of \(\nu\) under \(t\mapsto2\pi t\).
For smooth \(g\) compactly supported in \(\inter K\), both
\(A_g=g*\widetilde g\) and its reflection have support in \(U\).
Writing \(\mathcal F_{2\pi}\) for the transform in their convention gives
\(\langle\nu,\mathcal F_{2\pi}A_g\rangle
 =\langle\alpha,A_g(-\cdot)\rangle=A_g(0)\).
In angular frequencies this is \eqref{parseval}.

For general \(g\in L^2(K)\), choose smooth interior approximants in
\(L^2(K)\). The boundary has measure zero. Convergence also holds in
\(L^1\), since \(K\) is bounded, so the transforms converge pointwise to
\(\widehat g\). The isometry on the approximants gives a limit in
\(L^2(\mu)\). A subsequence with summable squared errors converges almost
everywhere to that limit, identifying it with \(\widehat g\). Thus \(\mu\)
satisfies \eqref{parseval} and attains the bound of Proposition~\ref{sampling}:
\[
 \max_{\mu\ {\rm satisfying}\ \eqref{parseval}}\mu(\{0\})=1/\T(2K).
\]
For the locally compact abelian group formulation with mild distributions see Broucke and R\'ev\'esz \cite{br}.

\subsection*{Products}
We recall the product formula of Kolountzakis and R\'ev\'esz~\cite[Corollary~2]{groups}, who also credit the Euclidean observation to Arestov and Berdysheva~\cite{abhex}. The sampling identity gives another proof.

\begin{proposition}\label{products}
For origin-symmetric convex bodies \(K,L\),
\(\T(2(K\times L))=\T(2K)\T(2L)\).
\end{proposition}
\begin{proof}
Tensoring tests gives
\(\T(2(K\times L))\ge\T(2K)\T(2L)\). For the opposite inequality take
the product of two sampling measures attaining the maximal atom.
Polarization gives the product isometry on finite sums of simple tensors.
Density and the pointwise-limit argument above extend it to
\(L^2(K\times L)\). The atom at zero has mass
\(1/(\T(2K)\T(2L))\), so Proposition~\ref{sampling} gives equality.
\end{proof}
In particular the volume ratio for \(K_\star^{\,n}\) exceeds
\((1+5\cdot10^{-45})^n\). No constant bounds that ratio in all dimensions.
\section{Equality and the size of the excess}
Which bodies satisfy the volume formula, and how large can its failure
be? Even in the plane, Theorem~\ref{generic} leaves both questions open.
\begin{enumerate}
\item Products give equality cases other than tiles and ellipsoids. For
example, a solid circular cylinder in \(\R^3\) is a product of an
interval and a disk. It is not an ellipsoid, and it cannot tile by
translations since every convex translational tile is a polytope \cite{mcm}. It also fails to be spectral since a spectral convex body must tile by translations \cite{lm}. What other equality cases occur?
\item Does the regular octagon have positive excess? Kolountzakis
\cite{oct} discusses this test case. The unrefereed working paper
\cite{erik1} reports bounds comparing the Tur\'an constant to packing determinants.
The octagon separation in \cite{erik2} concerns the Delsarte problem.
The strict Tur\'an example there is discrete. In an unrefereed report, Patel~\cite{patel} gives the upper bound \(\T(U)\le0.834603207540\) for the regular octagon \(U\) of inradius one. Put \(O=U/2\). Dividing \(U\) into eight triangles gives \(|O|=2\tan(\pi/8)=2(\sqrt2-1)\). Thus the reported bound gives
\[
 1\le\frac{\T(2O)}{|O|}\le\frac{0.834603207540}{2(\sqrt2-1)}<1.007456 .
\]
The question is whether the left inequality is strict. Remark~\ref{polygon} gives a polygon with strict gain but uses a very fine mesh. What is the least number of sides of a centrally symmetric polygon with positive excess?
\item Among origin-symmetric bodies with smooth boundary and positive curvature, is \(\N_d\) dense in the \(C^2\) topology on support functions? The construction in Section~\ref{creases} controls Hausdorff distance. Theorem~\ref{flat} restricts the size of any gain near a ball in the stronger topology.
\item Does the conclusion to every order in Theorem~\ref{flat} extend to arbitrary smooth paths through a ball? The proof here uses the finite polynomial degree of each profile coefficient. Smoothness alone gives no such degree bound.
\item How large can \(G(K)\) be in a fixed dimension? The product
construction gives growth with dimension but does not determine the
planar supremum.
\item For a prescribed small nonzero \(s\), let \(K\) have planar support
function \(h(\theta)=1+s\cos(4\theta)\). For \(|s|<1/15\),
\(h+h''=1-15s\cos(4\theta)>0\). Is \(G(K)>0\)? Theorem~\ref{flat} shows that a positive answer cannot be obtained by exhibiting a nonzero Taylor coefficient at the disk.
\end{enumerate}

\appendix
\makeatletter
\renewcommand{\@seccntformat}[1]{Appendix~\csname the#1\endcsname\quad}
\makeatother

\section{Exact lower certificate for the planar body}\label{lowercert}
In Proposition~\ref{criterion} use the four points from Section~\ref{plane}, in the displayed order, and take
\[
 \ell=2^{-10},\qquad \delta=10^{-8},\qquad R=10^5,\qquad \Lambda=10^{12}.
\]
Here \(q_0=16/225\) and
\(\|Q\|_\infty\le(32/5)^2+32/225<42<\delta R^2\).
It remains to check that the translated cubes stay inside \(2K_\star\)
and that the Fourier error on the radius-\(R\) ball is small enough for
\eqref{sign}.

\subsection*{Spatial clearance}
For \(V(x,y)=|y|+x^2+|x|+(|x|-1/4)_+\), the centers are in the set
\[
 Z=\{0\}\cup\{\epsilon p_j+\epsilon' p_k:j<k,\ \epsilon,\epsilon'=\pm1\}
       \cup\{\pm2(p_1-p_2)\}.
\]
The test for a shifted spatial point in \(2K_\star\) is \(V((v+w)/2)<1\) for \(v\in Z\), \(w\in[-4\ell,4\ell]^2\). For reproducibility one may form all centers by the following integer test. In units of \(1/16\), the list of \(p_j\) is \((0,16),(4,11),(-4,11),(8,0)\). For each pair \(j<k\) add and subtract, with both overall signs, and adjoin \((0,0),\pm(-8,10)\). At a center in integer coordinates \((X,Y)\), use \(x=X/32,\ y=Y/32\). Taking absolute coordinates for the test reduces the distinct pairs \((|X|,|Y|)\) to
\[
 (0,0),(0,22),(4,5),(4,11),(4,27),(8,0),(8,10),(8,16),(12,11).
\]
Direct substitution gives \(\max V(x,y)=63/64\). All nonzero \(v\) have \(\|v\|_\infty\ge5/16\). For \(|x|\le1\) the separate Lipschitz constants of \(V\) in \(x,y\) are \(4,1\). The shift at half scale is at most \(2\ell\) in each coordinate, so \(V\le63/64+10\ell<1\). Alternatively, \(V\) is coordinatewise increasing in the absolute coordinates, so the exact maximum over all 108 corners of the 27 boxes is obtained by replacing \((x,y)\) by \((|x|+2\ell,|y|+2\ell)\) in the nine listed tests. It is \(259969/262144\). This proves both the support and separation conditions without any approximate geometry.

\subsection*{Vertical-frequency clearance}
Write \(r=|(s,t-\Lambda)|\le R\) and \(F=\Lambda^2\widehat{\ind_{K_\star}}(s,t)\). Then \(1/t<2/\Lambda,\ (\Lambda/t)^2<2\), and \(|(\Lambda/t)^2-1|\le4r/\Lambda\). Using \(|P|<7\), Lemma~\ref{planarexp}, and \(s^2+14|s|+28\le35(1+s^2)\), we obtain
\[
 |F-P|\le \frac{28r+280(1+s^2)}{\Lambda}
 \le \frac{320(1+r^2)}{\Lambda}.
\]
The functions here are real, so \(F^2\ge P^2-2|P||F-P|\ge P^2-\delta(1+r^2)\). Outside this region \(\mathfrak b_\Lambda\ge0\) already. Inserting the constants in \eqref{loss} gives
\[
 D=\frac{16/225-10^{-8}(1+3/(2\ell^2))}{9\ell^2}
 =\frac{40832380928}{6328125}>6400.
\]
In particular \(0<D<|K_\star|\Lambda^4\) and \(D/(|K_\star|\Lambda^4-D)>5\cdot10^{-45}\). The normalized test proves the stated strict bound. By continuity of its integral under small contractions and strictness of the margin, it can be supported compactly in \(\inter(2K_\star)\) without losing the displayed lower bound.

\section{Exact upper certificate for the planar body}\label{uppercert}
For \(s\ge0\), write \(H_*(s)=h_{K_\star}((s,1))\). To compute it one maximizes \(sx+H(x)\) on \([0,1/2]\). The maximum occurs successively at the left endpoint, an interior critical point on the first arc, the intervening corner, a critical point on the second arc, and the right endpoint. This yields
\[
 H_*(s)=
 \begin{cases}
 1&0\le s\le1,\\
 1+(s-1)^2/4&1\le s\le3/2,\\
 11/16+s/4&3/2\le s\le5/2,\\
 5/4+(s-2)^2/4&5/2\le s\le3,\\
 s/2&s\ge3.
 \end{cases}
\]
A point in the first quadrant of the polar is \((st,t)\) with \(0\le t\le1/H_*(s)\). Its area element is \(t\,ds\,dt\). Thus the polar area is \(2g\), where
\[
 I_{k,m}=\int_0^\infty s^m H_*(s)^{-k}\,ds,\qquad g=I_{2,0}.
\]
The minimization in \eqref{delta} may be restricted to diagonal \(A\) by reflection symmetry and convexity. Write its lower-right entry as \(x_0\), its upper-left as \(x_1\). Homogeneity of \(h\) gives the argument \(u=(x_0+x_1s^2)/H_*^2-1\). The normalized angular measure in this quadrant is \(H_*^{-2}\,ds/g\), by the substitution \(s=\theta_1/\theta_2\). First minimize the purely quadratic objective \(3\int u^2H_*^{-2}\,ds/g\). Put
\[
 v=(I_{4,0},I_{4,2})^\top,\quad M=(I_{6,2i+2j})_{0\le i,j\le1},\quad x=M^{-1}v .
\]
The matrix is the Gram matrix of \(1,s^2\) against \(H_*^{-6}\,ds\), hence is positive definite. Expanding the square gives the stated normal equations. The solution actually lies in the quadratic branch of \(\Phi_2\) pointwise. Indeed \(x_0>.80740,\ x_1>.19727\) by the rational bounds below. On each of the four finite pieces \([l,r]\),
\[
 \frac{x_0+x_1s^2}{H_*(s)^2}\ge
 \frac{.80740+.19727\,l^2}{H_*(r)^2}>\frac23.
\]
On the infinite piece the ratio is at least \(4x_1>2/3\). By \eqref{phiform} the value and derivative of \(\Phi_2\) there are those of \(3u^2\). Since the gradient of the quadratic objective vanishes at \(x\), its supporting tangent also proves global optimality for the convex objective with \(\Phi_2\) (equivalently integrate its pointwise tangent inequality). In particular
\begin{equation}\label{fit}
 \Delta(K_\star)=3(1-v^\top x/g),\qquad
 \frac{\T(2K_\star)}{|K_\star|}\le
 \frac{\pi^2}{(29/12)g(1+\Delta(K_\star))}.
\end{equation}

\subsection*{Rational integral enclosures}
Only six integrals are needed. On \([0,3]\) let \(V=1-2H_*/3\), so \(0\le V\le1/3\). For each finite interval \([l,r]\) with its appropriate polynomial \(H_*\), use the lower polynomial
\[
 S_{k}(s)=(2/3)^k\sum_{j=0}^{32}\binom{k+j-1}{j}V(s)^j .
\]
The remainder in \(H_*^{-k}\) is at most \((2/3)^k \mathfrak r_k\), where
\[
 \mathfrak r_k=\binom{k+32}{33}3^{-33}/(1-(k+33)/102).
\]
Indeed the first omitted term of the binomial series is indexed by \(33\), and successive ratios are at most \((k+33)/102\) for \(j\ge33\). To enclose \(I_{k,m}\), sum \(\int_l^r s^m S_k(s)\,ds\) and add the exact infinite tail \(2^k3^{m-k+1}/(k-m-1)\) for the lower endpoint. For the upper endpoint also add \((2/3)^k \mathfrak r_k 3^{m+1}/(m+1)\). All exponents have \(k>m+1\). To specify the arithmetic completely, if \(b_i=[s^i]V^j\), start at \(b_0=1\), multiply successively by the listed polynomial \(V\), and replace each \(b_i s^{m+i}\) by \(b_i(r^{m+i+1}-l^{m+i+1})/(m+i+1)\).

The following integers \(n\) enclose each integral between \(n\,10^{-9}\) and \((n+1)10^{-9}\). They are obtained by the finite sums above.
\begin{center}
\begin{tabular}{lrr}\toprule
Quantity&\((k,m)\)&\(n\)\\\midrule
\(g\)&\((2,0)\)&3788477955\\
\(v_0\)&\((4,0)\)&2315038473\\
\(v_1\)&\((4,2)\)&9370406363\\
\(M_{00}\)&\((6,0)\)&1952645999\\
\(M_{01}\)&\((6,2)\)&3743273726\\
\(M_{11}\)&\((6,4)\)&32178731081\\\bottomrule
\end{tabular}
\end{center}
With \(\det M=M_{00}M_{11}-M_{01}^2\), we have
\[
 x_0=\frac{M_{11}v_0-M_{01}v_1}{\det M},\qquad
 x_1=\frac{M_{00}v_1-M_{01}v_0}{\det M}.
\]
Substituting the displayed intervals with outward bounds yields
\begin{align}
 .80740956&<x_0<.80740958,& .19727475&<x_1<.19727477,\\
 .0560243&<\Delta(K_\star)<.0560246. \notag
\end{align}
Using \(g>3.788477955\), \(\Delta>.0560243\) and \(\pi<355/113\) in \eqref{fit} proves the strict upper bound \(1.02081\). For the last elementary bound on \(\pi\), use \(\pi=16\arctan(1/5)-4\arctan(1/239)\), from the tangent addition formula with the angles in their first quadrant. In the first arctangent sum \(\sum_{j=0}^6(-1)^j t^{2j+1}/(2j+1)\) gives an upper bound, and in the second the sum through \(j=1\) gives a lower bound. The resulting upper bound is the exact rational
\[
 \frac{471661273023004128472}{150134446131591796875}<\frac{355}{113}.
\]
The ancillary file \texttt{anc/verify.py} in the source archive checks the six displayed
integral enclosures, the quadratic branch, and the strict final bound by
rational arithmetic. It also checks the clearance and gain in Appendix~\ref{lowercert} and the area margin of the polygon in Section~\ref{plane}.


\begin{thebibliography}{99}
\small\raggedright\setlength{\itemsep}{4pt}

\bibitem{abhex}
V.~V. Arestov and E.~E. Berdysheva, \emph{Turán's problem for positive definite functions with supports in a hexagon}, Proc. Steklov Inst. Math. (2001), suppl.~1, S20--S29. \href{https://www.mathnet.ru/eng/timm297}{MathNet}.

\bibitem{ab}
V.~V. Arestov and E.~E. Berdysheva, \emph{The Turán problem for a class of polytopes}, East J. Approx. \textbf{8} (2002), no.~3, 381--388.

\bibitem{bk}
Gabriele Bianchi and Michael Kelly, \emph{A {F}ourier analytic proof of the
  {B}laschke--{S}antal{\'o} inequality}, Proc. Amer. Math. Soc. \textbf{143}
  (2015), 4901--4912. \doi{10.1090/proc/12785}.

\bibitem{boas}
Ralph~P. Boas and Mark Kac, \emph{Inequalities for {F}ourier transforms of
  positive functions}, Duke Math. J. \textbf{12} (1945), 189--206. \doi{10.1215/S0012-7094-45-01215-4}.

\bibitem{bor}
K{\'a}roly~J. B{\"o}r{\"o}czky, \emph{Stability of the
  {B}laschke--{S}antal{\'o} and the affine isoperimetric inequality}, Adv.
  Math. \textbf{225} (2010), 1914--1928. \doi{10.1016/j.aim.2010.04.014}.

\bibitem{br}
Frederik Broucke and Szil{\'a}rd~Gy. R{\'e}v{\'e}sz, \emph{Duality for the
  {T}ur{\'a}n problem on locally compact {A}belian groups}, Preprint,
  \href{https://arxiv.org/abs/2612.03944v2}{arXiv:2612.03944v2}, 2026.

\bibitem{egr}
Werner Ehm, Tilmann Gneiting, and Donald Richards, \emph{Convolution roots of
  radial positive definite functions with compact support}, Trans. Amer. Math.
  Soc. \textbf{356} (2004), 4655--4685. \doi{10.1090/S0002-9947-04-03502-0}.

\bibitem{erik2}
Lluis Eriksson, \emph{Anisotropic {D}elsarte separation for the regular
  octagon, all-dimensions discrete {T}uran equality for radius-2 {L}ee balls,
  and certified sublattice {T}uran bounds}, Working paper,
  \href{https://airr.science/papers/ARR-2026-5NDWACFBKS97ES1R/versions/v1/}{AIRR
  ARR-2026-5NDWACFBKS97ES1R, v1}, 2026.

\bibitem{erik1}
Lluis Eriksson, \emph{Beating the lattice-packing upper bound for {T}uran's extremal
  problem on non-tiling convex bodies via exact finite-group {P}oisson
  duality}, Working paper,
  \href{https://airr.science/papers/ARR-2026-0K6KDFDE9G84ZSMN/versions/v1/}{AIRR
  ARR-2026-0K6KDFDE9G84ZSMN, v1}, 2026.

\bibitem{gab}
Jean-Pierre Gabardo, \emph{The Turán problem and its dual for positive definite functions supported on a ball in \(\mathbb R^d\)}, J. Fourier Anal. Appl. \textbf{30} (2024), no.~1, Paper No.~11. \href{https://doi.org/10.1007/s00041-024-10068-0}{doi:10.1007/s00041-024-10068-0}.

\bibitem{gabtalk}
Jean-Pierre Gabardo, \href{https://www-math.umd.edu/gcal_rss.php?html=&seminar_key=NW&year=2021}{\emph{Factorization of positive definite functions through convolution and the Turan problem}}, Norbert Wiener Center seminar, University of Maryland, 16 November 2020, abstract.

\bibitem{gor}
D.~V. Gorbachev, \emph{Extremum problem for periodic functions supported in a
  ball}, Math. Notes \textbf{69} (2001), 313--319. \doi{10.1023/A:1010275206760}.

\bibitem{hormander}
Lars H{\"o}rmander, \emph{The analysis of linear partial differential operators
  {I}: Distribution theory and {F}ourier analysis}, second ed., Springer, 1990. \doi{10.1007/978-3-642-61497-2}.

\bibitem{oct}
Mihail~N. Kolountzakis, \emph{Orthogonal {F}ourier analysis on domains}, Expo.
  Math. \textbf{44} (2026), no.~1, 125629. \href{https://doi.org/10.1016/j.exmath.2024.125629}{doi:10.1016/j.exmath.2024.125629}.

\bibitem{klm}
Mihail~N. Kolountzakis, Nir Lev, and M{\'a}t{\'e} Matolcsi, \emph{The
  {T}ur{\'a}n and {D}elsarte problems and their duals}, Preprint,
  \href{https://arxiv.org/abs/2510.10172v1}{arXiv:2510.10172v1}, 2025.

\bibitem{groups}
Mihail~N. Kolountzakis and Szil\'ard~Gy. R\'ev\'esz,
\emph{Tur\'an's extremal problem for positive definite functions on groups},
J. London Math. Soc. (2) \textbf{74} (2006), 475--496.
\doi{10.1112/S0024610706023234}.

\bibitem{kr}
Mihail~N. Kolountzakis and Szil{\'a}rd~Gy. R{\'e}v{\'e}sz, \emph{On a problem
  of {T}ur{\'a}n about positive definite functions}, Proc. Amer. Math. Soc.
  \textbf{131} (2003), 3423--3430. \doi{10.1090/S0002-9939-03-07023-0}.

\bibitem{lm}
Nir Lev and Máté Matolcsi, \emph{The Fuglede conjecture for convex domains is true in all dimensions}, Acta Math. \textbf{228} (2022), 385--420. \doi{10.4310/ACTA.2022.v228.n2.a3}. \href{https://arxiv.org/abs/1904.12262}{arXiv:1904.12262}.

\bibitem{manov}
A.~D. Manov, \emph{An extremal problem for positive definite functions with support in a ball}, Sb. Math. \textbf{215} (2024), no.~7, 920--931. \doi{10.4213/sm10006e}.

\bibitem{mcm}
Peter McMullen, \emph{Convex bodies which tile space by translation}, Mathematika \textbf{27} (1980), 113--121. \href{https://doi.org/10.1112/S0025579300010007}{doi:10.1112/S0025579300010007}.

\bibitem{patel}
R. Patel (Avonlabs), \emph{The Tur\'an extremal constant of the regular octagon}, \href{https://avonlabs.com/}{unrefereed research summary}, 13 December 2026. \href{https://github.com/ronak14p/regular-octagon-turan-constant-proof/tree/v1.0.0}{Repository, v1.0.0}.

\bibitem{survey}
Szil\'ard~Gy. R\'ev\'esz, \emph{Tur\'an's extremal problem on locally compact abelian groups}, Anal. Math. \textbf{37} (2011), 15--50. \doi{10.1007/s10476-011-0102-3}.

\bibitem{rud}
Walter Rudin, \emph{An extension theorem for positive-definite functions}, Duke Math. J. \textbf{37} (1970), 49--53. \doi{10.1215/S0012-7094-70-03706-3}.

\bibitem{siegel}
Carl~Ludwig Siegel, \emph{{\"U}ber {G}itterpunkte in convexen {K}{\"o}rpern und
  ein damit zusammenh{\"a}ngendes {E}xtremalproblem}, Acta Math. \textbf{65}
  (1935), 307--323. \doi{10.1007/BF02420949}.

\bibitem{stechkin}
S.~B. Stechkin, \emph{An extremal problem for trigonometric series with nonnegative coefficients} (Russian), Acta Math. Acad. Sci. Hungar. \textbf{23} (1972), 289--291.

\bibitem{venkov}
B.~A. Venkov, \emph{On a class of Euclidean polyhedra} (Russian), Vestnik Leningrad. Univ. Ser. Mat. Fiz. Khim. \textbf{9} (1954), no.~2, 11--31.

\end{thebibliography}
\end{document}